\documentclass[11pt,a4paper,reqno]{article}

\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{enumitem}
\usepackage{graphicx}
\usepackage{booktabs}
\usepackage{array}
\usepackage[hidelinks,hypertexnames=false]{hyperref}

\hypersetup{
  pdftitle={Sandwiched R\'enyi-2 bounds, quasi-free determinants, and mutual information doubling in even fermionic nets},
  pdfauthor={Ruifeng Cao},
  pdfkeywords={split property, sandwiched Renyi divergence, modular operator, quasi-free states, Majorana even subnet, mutual information decay}
}

\numberwithin{equation}{section}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}

\newtheorem{problem}[theorem]{Open Problem}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\cA}{\mathcal{A}}
\newcommand{\cB}{\mathcal{B}}
\newcommand{\cF}{\mathcal{F}}
\newcommand{\cH}{\mathcal{H}}
\newcommand{\cK}{\mathcal{K}}
\newcommand{\cM}{\mathcal{M}}
\newcommand{\cN}{\mathcal{N}}
\newcommand{\cR}{\mathcal{R}}
\newcommand{\fB}{\mathfrak{B}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\Z}{\mathbb{Z}}

\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\HS}{\mathrm{HS}}
\newcommand{\perm}{\operatorname{perm}}
\newcommand{\BKM}{\mathrm{BKM}}
\newcommand{\even}{\mathrm{even}}
\newcommand{\field}{\mathrm{field}}

\newcommand{\Spec}{\operatorname{spec}}
\newcommand{\sgn}{\operatorname{sgn}}
\newcommand{\Ran}{\operatorname{Ran}}
\newcommand{\Dom}{\operatorname{Dom}}
\newcommand{\id}{\mathrm{id}}
\newcommand{\dd}{\mathrm{d}}

\title{Sandwiched R\'enyi-2 bounds, quasi-free determinants,\\
and mutual information doubling in even fermionic nets}

\author{Ruifeng Cao\\[4pt]
\small School of Engineering, The University of Manchester,\\
\small Manchester M13 9PL, United Kingdom\\[2pt]
\small \href{mailto:ruifeng.cao@manchester.ac.uk}{\texttt{ruifeng.cao@manchester.ac.uk}}
\quad\textperiodcentered\quad
ORCID: \href{https://orcid.org/0000-0001-9077-9561}{\texttt{0000-0001-9077-9561}}}
\date{December 21, 2026}

\begin{document}
\maketitle

\begin{abstract}
This paper studies vacuum mutual information in local and even-parity orbifold quantum field theories through the standard-form quarter-power modular product operator and its quasi-free singular-value reductions. First, for any von Neumann algebra inclusion with a common cyclic and separating unit vector, the half-metric chi-squared divergence from the algebraic product functional equals the squared Hilbert--Schmidt norm of the modular product closure minus 1. Whenever this norm is finite, the vacuum extends uniquely to a normal state on the spatial tensor product without factor or separability assumptions. For factors on a separable Hilbert space, the sandwiched R\'enyi-2 divergence equals the logarithm of that squared norm and the inclusion is split, halving the trace-class split threshold of M\"obius-covariant nets. In particular, the free-probability twisted net of D'Antoni, Longo, and R\u{a}dulescu is split across the conformal distance window from half the natural logarithm of 2 to the natural logarithm of 2. Second, a unified weighted cross-covariance contraction yields exact quasi-free determinant formulas for zero-mean bosonic and parity-clamped even fermionic states, complemented by a two-mode near-pure pairing counterexample. Third, on the Majorana field and even-parity nets, the analysis proves half-line ultraviolet divergence of every Petz monotone chi-squared metric and conformal exponent quadrupling (to 4) and doubling (to 2) on massless intervals. For massive intervals, the exact field-net decay rate equals twice the mass, and high-precision lattice evidence is consistent with four times the mass on the even subnet, leaving the finite-interval massive Hilbert--Schmidt bound open.
\end{abstract}



\section{Introduction}\label{sec:intro}

Understanding how fast vacuum mutual information decays between causally separated regions is a central question at the interface of algebraic quantum field theory and quantum information theory. For a massive theory with a positive vacuum-sector mass gap, mutual information is expected to decay exponentially at twice that gap, double the rate of the slowest connected two-point function. Passing from a local fermionic field net to its even-parity orbifold subnet doubles the vacuum-sector mass gap and should therefore double the exponential decay rate from twice to four times the mass. Establishing such bounds directly in the continuum requires overcoming the absence of density matrices on local type~III\textsubscript{1} factors.

Several foundational results frame this analysis. For chiral free fermions, Longo and Xu~\cite[Theorem~3.18]{LongoXu2018} gave the first rigorous exact computation of Araki mutual information via singular integrals and Lieb's convexity. More recently, Xu~\cite[Theorem~1.1]{Xu2026} bounded vacuum mutual information in every conformal net by the logarithm of the conformal partition function at twice the conformal distance. This bound yields power-law decay governed by twice the lowest positive conformal weight. On the split property, Buchholz, D'Antoni, and Longo~\cite{BuchholzDAntoniLongo1990} established the modular nuclearity criterion and later deduced distal splitting for conformal nets above the trace-class threshold~\cite[Corollary~6.4]{BuchholzDAntoniLongo2007}. Fidaleo~\cite[Theorem~5]{Fidaleo1997} characterizes splitting for separable-predual factors via 2-factorability into Pisier's operator Hilbert space, recalling from D'Antoni and Longo~\cite[Corollary~1]{DAntoniLongo1983} that quasi-split and split coincide for factors.

Sandwiched R\'enyi divergences were introduced for matrices in~\cite{MullerLennert2013}, with data processing and monotonicity proved by Beigi~\cite{Beigi2013}. Extensions to arbitrary von Neumann algebras were constructed by Jen\v{c}ov\'a~\cite{Jencova2018} via Kosaki's noncommutative weighted spaces, and by Berta, Scholz, and Tomamichel~\cite{BertaScholzTomamichel2018} and Lashkari~\cite{Lashkari2019} via Araki--Masuda weighted spaces (equivalent above order~1 by~\cite[p.~2]{BertaScholzTomamichel2018}). Related subsystem-flow, Petz-recovery, and modular nuclearity criteria were recently investigated by Chen, Lashkari, and Leung~\cite{ChenLashkariLeung2026}. Taking~\cite{Xu2026} as background, this paper develops a self-contained sequence of results linking the standard-form quarter-power modular product operator to sandwiched R\'enyi-2 divergences, quasi-free determinant formulas, and mutual information decay in even-parity fermionic subnets.

Section~\ref{sec:standard-form} sets notation, proves the standard-form chi-squared identity and normal product extension (Theorem~\ref{thm:f2f-id}), and deduces split-distance halving (Corollary~\ref{cor:f7prime}). As an application, Proposition~\ref{prop:dlr-window} establishes the split window for the free-probability twisted net of D'Antoni, Longo, and R\u{a}dulescu and notes a conflict with an unproved preprint remark. Section~\ref{sec:quasifree} introduces the unified weighted cross-covariance contraction (Lemma~\ref{lem:unified-chat}), proves exact bosonic and parity-clamped fermionic determinant formulas (Theorems~\ref{thm:bosonic-chi2} and~\ref{thm:fermionic-g1}), and gives a two-mode near-pure pairing counterexample (Proposition~\ref{prop:f1f-ce}). Section~\ref{sec:continuum-even} proves half-line ultraviolet divergence of every Petz monotone chi-squared metric (Theorem~\ref{thm:g2-divergence}) and exact massless conformal exponent quadrupling and doubling (Theorem~\ref{thm:g5-conformal}). Section~\ref{sec:massive} proves the exact decay rate of twice the mass for the massive $1{+}1$-dimensional Majorana field net (Theorem~\ref{thm:f1cd}), compares continuum bounds with 14 archived high-precision lattice runs, and poses the bounded-interval massive Hilbert--Schmidt bound as Open Problem~\ref{prob:g4}. Appendix~\ref{app:tables} collects the detailed lattice tables and the full summary of independent exact and high-precision checks.

\section{Standard-form sandwiched R\'enyi-2 extension and split distance}
\label{sec:standard-form}

\subsection{Conventions, notation, and prior conformal bound}

For causally separated regions $A$ and $B$ whose local von Neumann algebras $\cA(A)$ and $\cA(B)$ satisfy the split property, the vacuum mutual information is defined by the Araki relative entropy
\begin{equation}\label{eq:intro-mi}
  I(A{:}B) := D\!\left(\omega\big|_{\cA(A)\vee\cA(B)} \,\middle\|\, \omega_A \otimes \omega_B\right),
\end{equation}
where $\omega$ is the vacuum state, $\omega_A := \omega|_{\cA(A)}$ and $\omega_B := \omega|_{\cA(B)}$ are its marginals, and $\omega_A \otimes \omega_B$ is pulled back via the normal product isomorphism $\cA(A) \vee \cA(B) \cong \cA(A) \bar{\otimes} \cA(B)$. In words, $I(A{:}B)$ measures the operational distinguishability of the joint vacuum from uncorrelated marginals across $A$ and $B$. We write $I_{\field}(A{:}B)$ for Eq.~\eqref{eq:intro-mi} on a local field net and $I_{\even}(A{:}B)$ on its $\Z_2$-even subnet. As background, for any conformal net $\cA$ and separated intervals of cross-ratio $x \in (0,1)$, Xu~\cite[Theorem~1.1]{Xu2026} proved the partition-function bound (writing $\log$ for the natural logarithm as in~\cite{Xu2026})
\begin{equation}\label{eq:xu-bound}
  0 \le I_{\cA}(x) \le \log Z_{\cA}(2s(x)) < \infty, \qquad Z_{\cA}(t) = \Tr e^{-t L_0},
\end{equation}
where $L_0$ is the conformal rotation generator and $s(x) = 2\operatorname{arcosh}(x^{-1/2})$ is the conformal distance. As $x \downarrow 0$, Eq.~\eqref{eq:xu-bound} yields $I_{\cA}(x) = O(x^{2h_*})$ for the lowest positive conformal weight $h_*$. Core notation is summarized in Table~\ref{tab:notation}.

\begin{table}[t]
\centering\footnotesize
\setlength{\tabcolsep}{4pt}
\caption{Summary of core notation grouped by topic (disambiguated locally when specialized).}
\label{tab:notation}
\begin{tabular}{@{}lll@{}}
\toprule
Symbol & Definition / intuitive meaning & First appearance \\
\midrule
\multicolumn{3}{@{}l}{\emph{Operator-algebraic setting}} \\
$\cN \subset \cM$, $\Omega$, $\omega$ & Local inclusion, cyclic-separating vector, vacuum & Sec.~\ref{sec:standard-form} \\
$\Delta_{\cM}, \Delta_{\cN}, J_{\cM}, J_{\cN}$ & Modular operators and conjugations & Sec.~\ref{sec:standard-form} \\
$T, \bar{T}, T_0$ & $\Delta_{\cM}^{1/4}\Delta_{\cN}^{-1/4}$, closure, and $\bar{T} - P_\Omega$ & Eq.~\eqref{eq:T-def}, Thm.~\ref{thm:f2f-id} \\
$\mathcal{D}_{\cN}, \mathcal{D}_{\cM'}$, $\fB, \varphi$ & Dense cores $v(\cN), u(\cM')$, product algebra, state & Eq.~\eqref{eq:vwu-def}, Lem.~\ref{lem:f1-f2} \\
\addlinespace[3pt]
\multicolumn{3}{@{}l}{\emph{Quasi-free contractions and invariants}} \\
$S_A, S_B, X$, $\delta_A, \delta_B$ & Two-point blocks and subspace modular ops. & Sec.~\ref{sec:quasifree} \\
$\Omega_{\mathrm{symp}} = \Omega_A \oplus \Omega_B$ & Real bosonic symplectic form & Sec.~\ref{sec:quasifree} \\
$\hat{C}, \hat{C}_\varepsilon$, $\Pi^A_\varepsilon, \Pi^B_\varepsilon$ & Weighted contraction and spectral cutoffs & Eqs.~\eqref{eq:chat-def}, \eqref{eq:chat-modular} \\
$\sigma_j, \sigma_1$ & Singular values of $\hat{C}$ & Thms.~\ref{thm:bosonic-chi2}, \ref{thm:fermionic-g1} \\
$M^2, Q_{1/2}, \Phi(\hat{C})$ & Elementary symmetric invariants of $\sigma^2$ & Eq.~\eqref{eq:sym-inv} \\
\addlinespace[3pt]
\multicolumn{3}{@{}l}{\emph{Continuum geometry and special functions}} \\
$L_0, s$, $L, R_d$ & Conformal gen., conformal dist., half-lines & Eq.~\eqref{eq:xu-bound}, Sec.~\ref{sec:continuum-even} \\
$d, \ell_A, \ell_B, \ell$, $z = md$ & Spatial gap, interval lengths, mass-distance & Sec.~\ref{sec:massive}, Fig.~\ref{fig:overview} \\
$K_\nu(z)$, $\mathcal{W}(q)$, $N(z)^2$ & Modified Bessel, elliptic weight, bound integral & Eq.~\eqref{eq:maj-2pt}, Thm.~\ref{thm:f1cd} \\
$B_{K_c}$, $\mathsf{M}_z$, $\Upsilon$ & Cutoff kernel, multiplication op., rapidity map & Sec.~\ref{sec:continuum-even}, Thm.~\ref{thm:g2-divergence} \\
\addlinespace[3pt]
\multicolumn{3}{@{}l}{\emph{Information measures}} \\
$D, \tilde{D}_2, \chi^2_{1/2}, \chi^2_{\BKM}, \chi^2_{(2)}$ & Araki, R\'enyi-2, $\chi^2$, and $(2,2)$-BKM divergences & Eqs.~\eqref{eq:intro-mi}, \eqref{eq:f2f-exact}, \eqref{eq:bkm-def}, \eqref{eq:t1-bkm} \\
$H_{\mathrm{bin}}, I_{\field}, I_{\even}$ & Binary entropy, field and $\Z_2$-even mutual infos. & Eq.~\eqref{eq:intro-mi}, Prop.~\ref{prop:f1f-ce} \\
\bottomrule
\end{tabular}
\end{table}

\begin{figure}[t]
\centering
\includegraphics[width=\textwidth]{fig1_geometry_dlr.pdf}
\caption{(a) Causal double cones of separated bounded intervals $A = (-\ell_A, 0)$ and $B = (d, d+\ell_B)$ separated by spatial distance $d$, shown alongside the separating facing half-lines $L = (-\infty, 0]$ and $R_d = [d, \infty)$ and the overlapping half-line $R_{(-\ell_A)} = (-\ell_A, \infty) \supset A \cup B$ illustrating the four-block obstruction of Open Problem~\ref{prob:g4}. (b) Exact curves for the free-Fock conformal net $\cA_1$ of Proposition~\ref{prop:dlr-window}: Hilbert--Schmidt chi-squared divergence $\|\bar{T}\|_{\HS}^2 - 1 = (e^{2s}-2)^{-1}$ (solid blue) and single-particle trace norm $\|\bar{T}^{(1)}\|_1 = (e^s - 1)^{-1}$ (dashed orange) versus conformal distance $s$. The shaded band $\tfrac{1}{2}\ln 2 < s \le \ln 2$ is split by Corollary~\ref{cor:f7prime} while lying outside the trace-class threshold $s > \ln 2$; the dot marks the verified check point $s = 0.55$ ($\|\bar{T}\|_{\HS}^2 - 1 = 0.9959$).}
\label{fig:overview}
\end{figure}

Figure~\ref{fig:overview} illustrates both the spacetime interval geometry appearing in Sections~\ref{sec:continuum-even}--\ref{sec:massive} and the exact conformal split window proved in Proposition~\ref{prop:dlr-window} below.

\subsection{Standard-form pairing, normal extension, and split-distance halving}

Let $\cN \subset \cM$ be von Neumann algebras acting on a Hilbert space $\cH$, and let $\Omega \in \cH$ be a unit vector that is cyclic and separating for both $\cN$ and $\cM$ (hence also for $\cN'$ and $\cM'$). Write $\omega = \langle \Omega, \cdot\,\Omega\rangle$, with modular operators and conjugations $(\Delta_{\cN}, J_{\cN})$ and $(\Delta_{\cM}, J_{\cM})$. Recall that $\Delta_{\cM'} = \Delta_{\cM}^{-1}$ and $J_{\cM'} = J_{\cM}$. Throughout, inner products are linear in the second variable.

To compare the vacuum with the algebraic product state through a single operator on $\cH$, define the unbounded quarter-power modular product operator
\begin{equation}\label{eq:T-def}
  T := \Delta_{\cM}^{1/4} \Delta_{\cN}^{-1/4}, \qquad \Dom(T) := \bigl\{\zeta \in \Dom(\Delta_{\cN}^{-1/4}) : \Delta_{\cN}^{-1/4}\zeta \in \Dom(\Delta_{\cM}^{1/4})\bigr\}.
\end{equation}
Here $\Delta_{\cM}$ and $\Delta_{\cN}$ are positive self-adjoint modular operators. Apply the contraction estimate in~\cite[pp.~6--7, preceding Corollary~2.2]{BuchholzDAntoniLongo2007} (and its von Neumann algebra form on p.~16) to $H_{\cN} = \overline{\cN_{\mathrm{sa}}\Omega} \subset H_{\cM} = \overline{\cM_{\mathrm{sa}}\Omega}$ at exponent $\tfrac{1}{4}$.\footnote{Theorem~2.3 of~\cite{BuchholzDAntoniLongo2007} is the Schroer--Wiesbrock identity $\Delta_1^{1/4}\Delta_2^{-it}\Delta_1^{-1/4} = e^{-2\pi t L_0}$ for $t \ge 0$; the contraction bound sits immediately before Corollary~2.2.} This shows that $T$ is densely defined and bounded with $\|T\| \le 1$; denote its bounded closure by $\bar{T} \in B(\cH)$.

To map algebraic product elements into Hilbert--Schmidt operators, introduce the vectors
\begin{equation}\label{eq:vwu-def}
\begin{aligned}
  v(x) &:= \Delta_{\cN}^{1/4} x\Omega \quad (x\in\cN), \\
  w(y') &:= \Delta_{\cM'}^{1/4} y'\Omega, \qquad
  u(y') := w(y'^*) = \Delta_{\cM}^{-1/4} y'^*\Omega \quad (y'\in\cM'),
\end{aligned}
\end{equation}
and set $\mathcal{D}_{\cN} := v(\cN)$ and $\mathcal{D}_{\cM'} := u(\cM') = w(\cM')$.

\begin{lemma}[Modular pairing]
\label{lem:f1-f2}
With notation as above:
\begin{enumerate}[leftmargin=*,label=(\alph*)]
  \item For every $x \in \cN$, $v(x) \in \Dom(T)$ and $T v(x) = \Delta_{\cM}^{1/4} x\Omega$.
  \item For all $x\in\cN$ and $y'\in\cM'$, $\omega(x y') = \langle u(y'), \bar{T} v(x)\rangle$, $\langle \Omega, v(x)\rangle = \omega(x)$, and $\langle u(y'), \Omega\rangle = \omega(y')$.
  \item $\bar{T}\Omega = \Omega$ and $\bar{T}^*\Omega = \Omega$; both $\mathcal{D}_{\cN}$ and $\mathcal{D}_{\cM'}$ are dense in $\cH$.
  \item $u(y') = J_{\cM} w(y')$, so $\langle u(y_j'), u(y_i')\rangle = \langle w(y_i'), w(y_j')\rangle$.
  \item Let $\fB := \cN \odot \cM'$ act on $\cH \otimes \cH$, $\xi_\varphi := \Omega \otimes \Omega$, and $\varphi := \langle \xi_\varphi, \cdot\,\xi_\varphi\rangle = \omega_{\cN} \otimes \omega_{\cM'}$ with modular operator $\Delta_\varphi = \Delta_{\cN} \otimes \Delta_{\cM'}$. For $Z = \sum_i x_i \otimes y_i' \in \fB$, set $\|Z\|_{1/2,\varphi} := \|\Delta_\varphi^{1/4} Z \xi_\varphi\|$ and $K_Z := \sum_i |v(x_i)\rangle\langle u(y_i')|$. Then $Z \mapsto K_Z$ is well-defined, linear, and injective, and satisfies
  \begin{equation}\label{eq:trace-pairing}
  \begin{aligned}
    \|Z\|_{1/2,\varphi}^2 &= \|K_Z\|_{\HS}^2, \qquad
    \varphi(Z) = \Tr(P_\Omega K_Z), \\
    \hat{\omega}(Z) &:= \sum_i \omega(x_i y_i') = \Tr(\bar{T} K_Z),
  \end{aligned}
  \end{equation}
  where $P_\Omega = |\Omega\rangle\langle\Omega|$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Since $v(x) \in \Ran(\Delta_{\cN}^{1/4}) = \Dom(\Delta_{\cN}^{-1/4})$, we have $\Delta_{\cN}^{-1/4}v(x) = x\Omega \in \cM\Omega \subset \Dom(\Delta_{\cM}^{1/2}) \subset \Dom(\Delta_{\cM}^{1/4})$.

(b) Because $x$ and $y'$ commute, $\omega(xy') = \langle y'^*\Omega, x\Omega\rangle$. Since $x\Omega \in \Dom(\Delta_{\cM}^{1/4})$ and $y'^*\Omega \in \Dom(\Delta_{\cM}^{-1/2}) \subset \Dom(\Delta_{\cM}^{-1/4})$, the spectral theorem for $\Delta_{\cM}$ gives
\begin{equation}\label{eq:pairing-spec}
  \langle y'^*\Omega, x\Omega\rangle = \langle \Delta_{\cM}^{-1/4}y'^*\Omega, \Delta_{\cM}^{1/4}x\Omega\rangle = \langle u(y'), \bar{T}v(x)\rangle.
\end{equation}
The remaining identities follow from $\Delta_{\cN}\Omega = \Delta_{\cM}\Omega = \Omega$.

(c) Setting $x=1$ gives $\bar{T}\Omega = \Omega$. For every $x\in\cN$, $\langle \Omega, \bar{T}v(x)\rangle = \omega(x) = \langle \Omega, v(x)\rangle$; density of $\mathcal{D}_{\cN}$ gives $\bar{T}^*\Omega = \Omega$. Indeed, $\cN\Omega$ is a core for $S_{\cN}$, hence for $\Delta_{\cN}^{1/2}$ (as $\|S_{\cN}\xi\| = \|\Delta_{\cN}^{1/2}\xi\|$), and therefore for $\Delta_{\cN}^{1/4}$ (whose graph norm is controlled by that of $\Delta_{\cN}^{1/2}$); thus $\mathcal{D}_{\cN}$ is dense in $\Ran(\Delta_{\cN}^{1/4})$, which is dense by injectivity of $\Delta_{\cN}^{1/4}$. Density of $\mathcal{D}_{\cM'} = \Delta_{\cM'}^{1/4}\cM'\Omega$ is identical.

(d) Writing $J = J_{\cM} = J_{\cM'}$ and using $J\Delta_{\cM'}^t J = \Delta_{\cM'}^{-t}$, we obtain
\begin{equation}\label{eq:u-jw}
  u(y') = \Delta_{\cM'}^{1/4} S_{\cM'} y'\Omega = \Delta_{\cM'}^{1/4} J \Delta_{\cM'}^{1/2} y'\Omega = J \Delta_{\cM'}^{-1/4} \Delta_{\cM'}^{1/2} y'\Omega = J w(y').
\end{equation}
Antiunitarity of $J$ yields $\langle u(y_j'), u(y_i')\rangle = \langle w(y_i'), w(y_j')\rangle$.

(e) Because $v$ is linear in $x$, $u$ is antilinear in $y'$, and $|v\rangle\langle u|$ is antilinear in $u$, the pairing is bilinear and induces a linear map on $\fB$. By functional calculus, $\Delta_\varphi^{1/4} Z\xi_\varphi = \sum_i v(x_i) \otimes w(y_i')$. Using part~(d),
\begin{equation}\label{eq:rz-hs}
\begin{aligned}
  \|Z\|_{1/2,\varphi}^2 &= \sum_{i,j} \langle v(x_i), v(x_j)\rangle \langle w(y_i'), w(y_j')\rangle \\
  &= \sum_{i,j} \langle v(x_i), v(x_j)\rangle \langle u(y_j'), u(y_i')\rangle = \Tr(K_Z^* K_Z) = \|K_Z\|_{\HS}^2.
\end{aligned}
\end{equation}
Injectivity holds because $\Delta_\varphi^{1/4}$ is injective, $\xi_\varphi$ is separating for $\cN \bar{\otimes} \cM'$, and $\cN \odot \cM' \hookrightarrow \cN \bar{\otimes} \cM'$ is injective. Part~(b) gives $\Tr(\bar{T}|v\rangle\langle u|) = \langle u, \bar{T}v\rangle = \omega(xy')$ and $\Tr(P_\Omega |v\rangle\langle u|) = \omega(x)\omega(y')$.
\end{proof}

Taking the supremum of the trace pairing in Eq.~\eqref{eq:trace-pairing} over $Z \in \fB$ yields the exact Hilbert--Schmidt identity and normal product extension.

\begin{theorem}[Standard-form $\chi^2_{1/2}$ identity, normal extension, and $\tilde{D}_2$]
\label{thm:f2f-id}
Let $\cN \subset \cM$ be von Neumann algebras on $\cH$ with a common cyclic and separating unit vector $\Omega$, without assuming splitting, factoriality, or separability of $\cH$. Set $\bar{T} = \overline{\Delta_{\cM}^{1/4}\Delta_{\cN}^{-1/4}}$, $\fB = \cN \odot \cM'$, and $\varphi = \omega_{\cN} \otimes \omega_{\cM'}$.
\begin{enumerate}[leftmargin=*,label=(\roman*)]
  \item (\emph{Exact identity.}) In $[0,\infty]$,
  \begin{equation}\label{eq:f2f-exact}
    \chi^2_{1/2}(\hat{\omega}, \varphi) := \sup_{0 \neq Z \in \fB} \frac{|\hat{\omega}(Z) - \varphi(Z)|^2}{\|Z\|_{1/2,\varphi}^2}
    = \|\bar{T} - P_\Omega\|_{\HS}^2 = \|\bar{T}\|_{\HS}^2 - 1.
  \end{equation}
  \item (\emph{Explicit normal extension and Riesz norm.}) If $\|\bar{T}\|_{\HS} < \infty$, then $\hat{\omega}$ extends uniquely to a normal state $\tilde{\omega}$ on $\cN \bar{\otimes} \cM'$ given by $\tilde{\omega}(Z) = \langle \eta, \Delta_\varphi^{1/4} Z\xi_\varphi\rangle$ for a unique $\eta \in \cH \otimes \cH$ satisfying $\|\eta\| = \|\bar{T}\|_{\HS}$. Under the unitary $\Phi_{\HS} : \cH \otimes \cH \to \mathcal{S}_2(\cH)$ defined by $\Phi_{\HS}(a\otimes b) = |a\rangle\langle J_{\cM} b|$, one has $\eta = \Phi_{\HS}^{-1}(\bar{T}^*)$ and $\xi_\varphi = \Phi_{\HS}^{-1}(P_\Omega)$.
  \item (\emph{Quasi-split and $\tilde{D}_2$ bound.}) Assume further that $\cN$ and $\cM'$ are factors and $\|\bar{T}\|_{\HS} < \infty$. Then $\Psi(x\otimes y') = xy'$ extends to a normal $*$-isomorphism $\Psi : \cN \bar{\otimes} \cM' \xrightarrow{\sim} \cN \vee \cM'$ with $\omega \circ \Psi = \tilde{\omega}$ (so on separable $\cH$, $\cN \subset \cM$ is quasi-split~\cite[Definition~3]{Fidaleo1997}). Denoting by $\tilde{D}_\alpha$ Jen\v{c}ov\'a's sandwiched R\'enyi divergence~\cite{Jencova2018} on $\cN \vee \cM'$ with respect to $\varphi \circ \Psi^{-1}$,
  \begin{equation}\label{eq:f2f-d2}
    D(\omega \| \varphi \circ \Psi^{-1}) \le \tilde{D}_2(\omega \| \varphi \circ \Psi^{-1}) = \ln \|\bar{T}\|_{\HS}^2.
  \end{equation}
\end{enumerate}
\end{theorem}

\paragraph{Physical interpretation.}
Equation~\eqref{eq:f2f-exact} measures how strongly the vacuum deviates from a product state through the Hilbert--Schmidt norm of $\bar{T}$. It replaces trace-class nuclearity with a strictly weaker square-summable criterion and delivers the explicit mutual-information bound in Eq.~\eqref{eq:f2f-d2}.

\paragraph{Proof mechanism.}
Lemma~\ref{lem:f1-f2}(e) turns the algebraic supremum into a trace-pairing norm on dense finite-rank operators, yielding Eq.~\eqref{eq:f2f-exact} by strong lower semicontinuity. When $\bar{T}$ is Hilbert--Schmidt, Riesz duality via $\Phi_{\HS}$ constructs $\tilde{\omega}$ as a norm limit of vector functionals, GNS intertwining produces the normal isomorphism $\Psi$, and Haagerup--Kosaki $L_2$-space identification gives $\tilde{D}_2 = \ln\|\bar{T}\|_{\HS}^2$.

\begin{proof}
(i) Set $T_0 := \bar{T} - P_\Omega$ and $\cK_0 := \{K_Z : Z \in \fB\} = \operatorname{span}\{|v\rangle\langle u| : v \in \mathcal{D}_{\cN}, u \in \mathcal{D}_{\cM'}\}$. By Lemma~\ref{lem:f1-f2}(e), $\chi^2_{1/2}(\hat{\omega},\varphi) = \sup_{0\neq K \in \cK_0} |\Tr(T_0 K)|^2 / \|K\|_{\HS}^2$. If $T_0$ is Hilbert--Schmidt, Cauchy--Schwarz yields ``$\le$''. Conversely, given any nonzero finite-rank operator $K_0 = \sum_{k=1}^{r_0} |a_k\rangle\langle b_k|$, Lemma~\ref{lem:f1-f2}(c) gives sequences $v_k^{(n)} \to a_k$ and $u_k^{(n)} \to b_k$ in $\cH$, so $K_n = \sum_{k=1}^{r_0} |v_k^{(n)}\rangle\langle u_k^{(n)}| \in \cK_0$ converges to $K_0$ in trace and Hilbert--Schmidt norms; thus $|\Tr(T_0 K_0)|/\|K_0\|_{\HS} \le \chi^2_{1/2}(\hat{\omega},\varphi)^{1/2}$. If $T_0 = 0$, the claim is trivial; otherwise, setting $K_0 = P T_0^* P$ for finite-rank orthogonal projections $P \uparrow 1$ (with $P T_0 P \neq 0$) yields $\|P T_0 P\|_{\HS}^2 \le \chi^2_{1/2}(\hat{\omega},\varphi)$, and strong lower semicontinuity gives $\sup_P \|P T_0 P\|_{\HS}^2 = \|T_0\|_{\HS}^2$ in $[0,\infty]$. By Lemma~\ref{lem:f1-f2}(c), $\bar{T}P_\Omega = P_\Omega\bar{T} = P_\Omega$, so $\bar{T} = P_\Omega \oplus (1-P_\Omega)\bar{T}(1-P_\Omega)$ and $\|\bar{T}\|_{\HS}^2 = 1 + \|T_0\|_{\HS}^2$.

(ii) Assume $\|\bar{T}\|_{\HS} < \infty$. Antiunitarity of $J_{\cM}$ gives
\begin{equation}\label{eq:phi-hs-unitary}
  \langle \Phi_{\HS}(a\otimes b), \Phi_{\HS}(c\otimes d)\rangle_{\HS} = \langle a, c\rangle \langle J_{\cM}d, J_{\cM}b\rangle = \langle a, c\rangle \langle b, d\rangle,
\end{equation}
so $\Phi_{\HS}$ extends to a unitary $\cH\otimes\cH \to \mathcal{S}_2(\cH)$. By Lemma~\ref{lem:f1-f2}(d)--(e), $\Phi_{\HS}(\Delta_\varphi^{1/4}Z\xi_\varphi) = K_Z$ for all $Z\in\fB$, and hence
\begin{equation}\label{eq:riesz-eta}
  \hat{\omega}(Z) = \Tr(\bar{T} K_Z) = \langle \bar{T}^*, K_Z\rangle_{\HS} = \langle \eta, \Delta_\varphi^{1/4} Z\xi_\varphi\rangle, \qquad \eta := \Phi_{\HS}^{-1}(\bar{T}^*),
\end{equation}
with $\|\eta\| = \|\bar{T}^*\|_{\HS} = \|\bar{T}\|_{\HS}$ and $\Phi_{\HS}^{-1}(P_\Omega) = \Omega\otimes\Omega = \xi_\varphi$.

For any $\zeta \in \Dom(\Delta_\varphi^{1/4})$, the functional $Z \mapsto \langle \zeta, \Delta_\varphi^{1/4} Z\xi_\varphi\rangle = \langle \Delta_\varphi^{1/4}\zeta, Z\xi_\varphi\rangle$ is normal. Moreover, for all $Z \in \cN\bar{\otimes}\cM'$,
\begin{equation}\label{eq:norm-control}
  \|\Delta_\varphi^{1/4} Z\xi_\varphi\|^2 = \langle Z\xi_\varphi, \Delta_\varphi^{1/2} Z\xi_\varphi\rangle = \langle Z\xi_\varphi, J_\varphi Z^*\xi_\varphi\rangle \le \|Z\|^2,
\end{equation}
so norm approximation of $\eta$ by $\zeta_n \in \Dom(\Delta_\varphi^{1/4})$ gives norm convergence of normal functionals; hence $\tilde{\omega}$ is normal. Writing $\pi_1(x\otimes y') = xy'$, Kaplansky density supplies a bounded net $Z_\alpha \in \fB$ converging strong$^*$ to $Z \in \cN\bar{\otimes}\cM'$, so $\tilde{\omega}(Z^* Z) = \lim_\alpha \|\pi_1(Z_\alpha)\Omega\|^2 \ge 0$ and $\tilde{\omega}(1) = 1$. Uniqueness follows from $\sigma$-weak density of $\fB$.

(iii) Let $(\cH_{\tilde{\omega}}, \pi_{\tilde{\omega}}, \xi_{\tilde{\omega}})$ be the GNS triple of the normal state $\tilde{\omega}$. Since $\pi_1(\fB)\Omega \supset \cN\Omega$ is dense in $\cH$ and $\pi_{\tilde{\omega}}(\fB)\xi_{\tilde{\omega}}$ is dense in $\cH_{\tilde{\omega}}$, the isometry $\pi_1(Z)\Omega \mapsto \pi_{\tilde{\omega}}(Z)\xi_{\tilde{\omega}}$ extends to a unitary $U_{\mathrm{GNS}} : \cH \to \cH_{\tilde{\omega}}$ intertwining $\pi_1$ and $\pi_{\tilde{\omega}}$ with $U_{\mathrm{GNS}}\Omega = \xi_{\tilde{\omega}}$. Thus $\Psi(Z) := U_{\mathrm{GNS}}^*\pi_{\tilde{\omega}}(Z)U_{\mathrm{GNS}}$ is a normal $*$-homomorphism onto $\cN\vee\cM'$ with $\Psi(x\otimes y') = xy'$ and $\omega\circ\Psi = \tilde{\omega}$. By Tomita's commutation theorem, $(\cN\bar{\otimes}\cM')' = \cN'\bar{\otimes}\cM$, so $\cN\bar{\otimes}\cM'$ is a factor and $\ker\Psi = \{0\}$.

To identify $\tilde{D}_2(\tilde{\omega}\|\varphi)$ in Kosaki's noncommutative $L_p$-space formulation~\cite{Jencova2018} (numbering from arXiv:1609.08462v4), let $\cR = \cN\bar{\otimes}\cM'$ ($\sigma$-finite since $\xi_\varphi$ is separating) with Haagerup density $h_\varphi \in L_1(\cR)_+$. In $L_2(\cR)$ ($\langle a,b\rangle_{L_2} = \tr(a^*b)$, $\xi_\varphi = h_\varphi^{1/2}$), setting $k_Z = h_\varphi^{1/4} Z h_\varphi^{1/4}$ and $h_Z = h_\varphi^{1/2} Z h_\varphi^{1/2} \in L_\infty(\cR,\varphi)$ gives
\begin{equation}\label{eq:haagerup-norm}
  \|k_Z\|_{L_2}^2 = \tr(h_\varphi^{1/4} Z^* h_\varphi^{1/2} Z h_\varphi^{1/4}) = \tr(h_\varphi^{1/2} Z^* h_\varphi^{1/2} Z) = \langle Z\xi_\varphi, \Delta_\varphi^{1/2} Z\xi_\varphi\rangle = \|Z\|_{1/2,\varphi}^2.
\end{equation}
By~\cite[Theorem~2.3 and Section~2]{Jencova2018}, $i_2(k) = h_\varphi^{1/4} k h_\varphi^{1/4}$ is an isometric isomorphism $L_2(\cR) \xrightarrow{\sim} L_2(\cR,\varphi)$ with dense image $\{h_Z : Z\in\cR\} = L_\infty(\cR,\varphi)$. Since $\Delta_\varphi^{1/4}\fB\xi_\varphi$ is dense in $\cH\otimes\cH$, the supremum
\begin{equation}\label{eq:q2-sup}
  Q_2(\tilde{\omega}\|\varphi) := \sup_{0\neq Z \in \cR} \frac{|\tilde{\omega}(Z)|^2}{\|Z\|_{1/2,\varphi}^2}
\end{equation}
equals $\|\eta\|^2 = \|\bar{T}\|_{\HS}^2 < \infty$. Thus $k_Z \mapsto \tilde{\omega}(Z)$ is represented by a unique $k' \in L_2(\cR)$ with $\|k'\|_{L_2} = \|\bar{T}\|_{\HS}$ and $h_{\tilde{\omega}} = i_2(k'^*) \in L_2(\cR,\varphi)$, yielding $\tilde{D}_2(\tilde{\omega}\|\varphi) = 2\ln\|h_{\tilde{\omega}}\|_{2,\varphi} = \ln\|\bar{T}\|_{\HS}^2$. By~\cite[Proposition~3.7(i)--(ii) and Proposition~3.8(ii)]{Jencova2018}, $D(\tilde{\omega}\|\varphi) \le \tilde{D}_2(\tilde{\omega}\|\varphi)$, with data processing~\cite[Theorem~3.14]{Jencova2018}. Transporting through $\Psi$ completes the proof.
\end{proof}

\begin{remark}[A degenerate test case ($T = I$)]
\label{rem:t-identity-trap}
A tensor-product bipartite inclusion $\cN = B(\cH_A)\otimes 1 \subset \cM = B(\cH_A\otimes\cH_B)$ in a product state gives $\Delta_{\cM} = \Delta_{\cN}\otimes \Delta_B$ and thus $T = I$ on the $\cN$-sector, failing to test modular noncommutativity. Any non-degenerate benchmark requires a \emph{proper} inclusion with noncommuting modular operators. Appendix~\ref{app:tables} tests the non-cyclic identity $Q_2 = \|\Delta_{\cM}^{1/4}\iota_{\cN}\Delta_{\cN}^{-1/4}\|_{\HS}^2$ on $30$ random full-rank vectors for $M_2(\C)\otimes I_2\otimes I_4 \subset M_4(\C)\otimes I_4$ on $\C^4\otimes\C^4$, where $\|T\iota_{\cN} - \iota_{\cN}\|_{\HS} \ge 0.1606$ and $|Q_2 - \|T\iota_{\cN}\|_{\HS}^2| \le 2.31\times 10^{-14}$.
\end{remark}

\begin{remark}[Relationship to D'Antoni--Longo~\cite{DAntoniLongo1983} and Fidaleo~\cite{Fidaleo1997}]
\label{rem:f4prime-literature}
When $\cN \subset \cM$ are factors on a \emph{separable} Hilbert space $\cH$ with $\|\bar{T}\|_{\HS} < \infty$, Theorem~\ref{thm:f2f-id}(iii) yields quasi-split, which implies the split property $\cN \subset \mathcal{P}_{\mathrm{I}} \subset \cM$ for a type~$\mathrm{I}$ factor $\mathcal{P}_{\mathrm{I}}$ by~\cite[Corollary~1]{DAntoniLongo1983} (recalled in~\cite[Corollary~1]{Fidaleo1997}). For type~$\mathrm{III}$ factors this follows directly without~\cite{DAntoniLongo1983}: both faithful normal representations $\id$ and $\Psi$ of $\cR = \cN\bar{\otimes}\cM'$ have properly infinite type~$\mathrm{III}$ commutants on separable $\cH$, so $\Psi$ is spatially implemented by a unitary $U_{\mathrm{sp}} : \cH\otimes\cH \to \cH$ and $\mathcal{P}_{\mathrm{I}} := U_{\mathrm{sp}}(B(\cH)\otimes 1)U_{\mathrm{sp}}^*$ splits $\cN \subset \cM$. Fidaleo~\cite[Theorem~5]{Fidaleo1997} characterizes splitting via $2$-factorability into Pisier's operator Hilbert space $\mathrm{OH}$, whereas Theorem~\ref{thm:f2f-id}(i)--(ii) avoids factoriality and separability and supplies the explicit Riesz norm $\|\eta\| = \|\bar{T}\|_{\HS}$.
\end{remark}

\begin{corollary}[Split distance halving]
\label{cor:f7prime}
Let $\cA$ be a local (or twisted-local) M\"obius-covariant net on $S^1$ with unique vacuum, positive energy, and local algebras that are factors on a separable Hilbert space. Suppose $\Tr_{\cH_0}(e^{-s_0 L_0}) < \infty$ for some $s_0 > 0$. Then for every pair of intervals $I \Subset \tilde{I}$ with conformal distance $s(\tilde{I}, I) \ge s_0/2$, the inclusion $\cA(I) \subset \cA(\tilde{I})$ is split.
\end{corollary}

\begin{proof}
Map $(I,\tilde{I})$ by M\"obius covariance to a standard pair $(I_s, \tilde{I})$ with $s = s(\tilde{I}, I)$. By~\cite[Proposition~3.1]{BuchholzDAntoniLongo2007} (and~\cite[Proposition~2.2(ii)]{DAntoniLongoRadulescu2001} in the twisted-local case), $\bar{T} = e^{-sL_0} V_s$ for a unitary $V_s$. Thus $\|\bar{T}\|_{\HS}^2 = \Tr_{\cH_0}(e^{-2sL_0}) \le \Tr_{\cH_0}(e^{-s_0 L_0}) < \infty$ whenever $2s \ge s_0$. Reeh--Schlieder~\cite[Theorem~2.1(i)]{DAntoniLongoRadulescu2001} ensures that $\Omega$ is cyclic and separating, so Theorem~\ref{thm:f2f-id}(iii) and Remark~\ref{rem:f4prime-literature} imply the split property.
\end{proof}

Corollary~\ref{cor:f7prime} halves both the trace-class threshold $s > s_0$ of~\cite[Corollary~6.4]{BuchholzDAntoniLongo2007} and the contraction threshold $\|\bar{T}^{(1)}\|_1 < 1$ of~\cite[Proposition~4.11]{CorreaDaSilvaLechner2023} on free-Fock nets, as visualized in Fig.~\ref{fig:overview}(b).

\begin{proposition}[The D'Antoni--Longo--R\u{a}dulescu $\cA_1$ window]
\label{prop:dlr-window}
Let $\cA_1$ be the conformal net on $S^1$ built on the full Boltzmann Fock space $\cF(\cH^{(1)})$ over the irreducible lowest-weight-$1$ positive-energy representation of $\mathrm{PSL}(2,\R)$~\cite{DAntoniLongoRadulescu2001} (the $T_{\mathrm{tw}}=0$ case of~\cite[Example~2.3]{CorreaDaSilvaLechner2023}). For every pair of intervals $I \Subset \tilde{I}$ with conformal distance $s = s(\tilde{I}, I) > \tfrac{1}{2}\ln 2$,
\begin{equation}\label{eq:dlr-trace}
  \|\bar{T}\|_{\HS}^2 = \Tr_{\cF(\cH^{(1)})}\!\bigl(e^{-2s L_0}\bigr) = \frac{e^{2s} - 1}{e^{2s} - 2} < \infty,
\end{equation}
and hence $\cA_1(I) \subset \cA_1(\tilde{I})$ is split by Corollary~\ref{cor:f7prime}. In particular, the window $\tfrac{1}{2}\ln 2 < s \le \ln 2$ is split while lying outside both $s > \ln 2$~\cite[Corollary~6.4]{BuchholzDAntoniLongo2007} and $\|\bar{T}^{(1)}\|_1 = (e^s - 1)^{-1} < 1$~\cite[Proposition~4.11]{CorreaDaSilvaLechner2023}.
\end{proposition}

\begin{proof}
The single-particle generator $L_0$ has spectrum $\{1,2,3,\dots\}$ with multiplicity~$1$ (in the convention $H_{\mathrm{DLR}} = 2\pi L_0$ of~\cite[Proposition~3.8]{DAntoniLongoRadulescu2001}, $\Spec(H_{\mathrm{DLR}}) = \{2\pi n\}$ and $s_0 = 2\pi\beta > \ln 2$). On the full Fock space, the total multiplicity of $L_0 = n$ equals the number of ordered compositions of $n$, giving $m_0 = 1$ and $m_n = 2^{n-1}$ for $n \ge 1$. For $u_{\mathrm{DLR}} := e^{-2s} < \tfrac{1}{2}$ (i.e., $s > \tfrac{1}{2}\ln 2$),
\begin{equation}\label{eq:dlr-geom}
  \Tr_{\cF(\cH^{(1)})}(e^{-2s L_0}) = 1 + \sum_{n=1}^\infty 2^{n-1} u_{\mathrm{DLR}}^n = 1 + \frac{u_{\mathrm{DLR}}}{1 - 2u_{\mathrm{DLR}}} = \frac{e^{2s} - 1}{e^{2s} - 2} < \infty.
\end{equation}
Twisted locality~\cite[p.~13]{DAntoniLongoRadulescu2001} gives Bisognano--Wichmann~\cite[Proposition~2.2(ii)]{DAntoniLongoRadulescu2001}; irreducibility gives vacuum uniqueness~\cite[Proposition~2.4]{DAntoniLongoRadulescu2001}, with $\bigvee_I \cA_1(I) = B(\cF)$ and $\bigcap_I \cA_1(I) = \C$; and each $\cA_1(I)$ is a separable type~$\mathrm{III}_1$ factor~\cite[Corollary~3.6]{DAntoniLongoRadulescu2001}. Corollary~\ref{cor:f7prime} therefore yields splitting for every $s > \tfrac{1}{2}\ln 2$.
\end{proof}

\begin{remark}[Tension with an unproved remark in~\cite{DAntoniLongoRadulescu2001}]
\label{rem:dlr-remark}
Proposition~3.1 and Theorem~3.9 of~\cite{DAntoniLongoRadulescu2001} rule out the \emph{local} split property of $\cA_n$ using an increasing sequence $I_k \uparrow I$ with $s(I, I_k) \to 0$, which is compatible with Proposition~\ref{prop:dlr-window}. However, at the end of arXiv:math/9810003v1 (p.~14) there appears an unproved remark claiming that $\cA_n$ fails even distal splitting, contradicting both Proposition~\ref{prop:dlr-window} (for $s > \tfrac{1}{2}\ln 2$) and~\cite[Corollary~6.4]{BuchholzDAntoniLongo2007} (for $s > \ln 2$). Whether the printed journal text in \emph{J.\ Operator Theory} 45 (2001), 195--208 retains or revises that remark remains to be verified against the printed copy.
\end{remark}

\section{Quasi-free \texorpdfstring{$\chi^2_{1/2}$}{chi2(1/2)} determinants and parity clamping}
\label{sec:quasifree}

We now show that both bosonic (CCR) and fermionic (CAR) zero-mean quasi-free states admit exact $\chi^2_{1/2}$ determinant formulas governed by the same weighted cross-covariance contraction $\hat{C}$.

\subsection{Unified weighted contraction \texorpdfstring{$\hat{C}$}{C-hat}}

Let $\cK = \cK_A \oplus \cK_B$ be a complexified one-particle space equipped with an antiunitary involution $\Gamma$ preserving $\cK_A$ and $\cK_B$, and let $S = \begin{pmatrix} S_A & X \\ X^* & S_B \end{pmatrix}$ be a self-adjoint block operator satisfying $0 \le S \le 1$. In the CAR setting, $\omega(B_{\mathrm{CAR}}(f)^*B_{\mathrm{CAR}}(g)) = \langle f, Sg\rangle$ with $\Gamma S\Gamma = 1 - S$, so $0 \le \begin{pmatrix}1-S_A & X\\ X^* & 1-S_B\end{pmatrix}$ after conjugating by $\mathrm{diag}(1,-1)$. In the CCR setting with symplectic form $\Omega_{\mathrm{symp}} = \Omega_A \oplus \Omega_B$ and marginal covariance inner product $\mu = \mu_A \oplus \mu_B$, $\omega(B_{\mathrm{CCR}}(f)^*B_{\mathrm{CCR}}(g)) = \tfrac{1}{2}(\mu_{\C} + i\Omega_{\mathrm{symp},\C})(f,g)$ gives $S_A = \tfrac{1}{2}(1+i\hat{R}_A)$ and $X = \tfrac{1}{2}\gamma_A^{-1/2}\gamma_{AB}\gamma_B^{-1/2}$ in $\mu$-orthonormal coordinates, with $\Gamma S_A\Gamma = 1 - S_A$ and both block matrices positive.

\begin{lemma}[Unified contraction and modular form]
\label{lem:unified-chat}
Assume $S_A, S_B$ have no eigenvalues $0$ or $1$ (in finite dimensions, $0 < S_A, S_B < 1$). Define
\begin{equation}\label{eq:chat-def}
  \hat{C} := \bigl(S_A(1-S_A)\bigr)^{-1/4}\, X \,\bigl(S_B(1-S_B)\bigr)^{-1/4}
\end{equation}
on the spectral-cutoff subspaces $\Pi^A_\varepsilon = \mathbf{1}_{[\varepsilon,1-\varepsilon]}(S_A)$ and $\Pi^B_\varepsilon = \mathbf{1}_{[\varepsilon,1-\varepsilon]}(S_B)$ for $\varepsilon \in (0, \tfrac{1}{2})$. Then:
\begin{enumerate}[leftmargin=*,label=(\alph*)]
  \item $\|\hat{C}\| \le 1$, so $\hat{C}$ extends uniquely to a contraction $\cK_B \to \cK_A$.
  \item In real finite-mode coordinates, $\hat{C}$ has the same singular values (with multiplicity) as
  \begin{equation}\label{eq:chat-real}
  \begin{aligned}
    \hat{C}_{\mathrm{CCR}} &= (1+\hat{R}_A^2)^{-1/4}\gamma_A^{-1/2}\gamma_{AB}\gamma_B^{-1/2}(1+\hat{R}_B^2)^{-1/4}, \qquad \hat{R}_O = \gamma_O^{-1/2}\Omega_O\gamma_O^{-1/2}, \\
    \hat{C}_{\mathrm{CAR}} &= (1+\Sigma_A^2)^{-1/4}\Sigma_{AB}(1+\Sigma_B^2)^{-1/4},
  \end{aligned}
  \end{equation}
  where $\gamma$ is the real bosonic covariance ($\gamma \ge i\Omega_{\mathrm{symp}}$) and $\Sigma$ is the real skew-symmetric fermionic covariance ($\langle m_a m_b\rangle = \delta_{ab} + i\Sigma_{ab}$, $\|\Sigma\|\le 1$).
  \item Let $H \subset \cH_1$ be a standard subspace with Tomita operator $\mathfrak{s}_H = j_H\delta_H^{1/2}$. The real-orthogonal projection onto $H$ equals $E_H = (1+\delta_H)^{-1} + \mathfrak{s}_H(1+\delta_H)^{-1}$, with complex-linear part $\tfrac{1}{2}(E_H - iE_H i) = (1+\delta_H)^{-1}$. For Fock vacua whose $S_A, S_B$ have no eigenvalues $0,1$ (and $\tfrac{1}{2}$ for CCR), defining $\Theta_O : \cK_O \to \cH_1$ as $P|_{\cK_O}$ (CAR) or the complex-linear extension of $\cK_O^\Gamma \to H_O$ (CCR) with polar decomposition $\Theta_O = V_O S_O^{1/2}$ (CAR) or $\Theta_O = V_O(2S_O)^{1/2}$ (CCR) yields
  \begin{equation}\label{eq:chat-modular}
    \hat{C}_\varepsilon = V_A^* \mathbf{1}_\varepsilon(\delta_A)\,\delta_A^{-1/4}\delta_B^{-1/4}\,\mathbf{1}_\varepsilon(\delta_B)\,V_B, \qquad
    \mathbf{1}_\varepsilon(\delta) = \mathbf{1}_{[\varepsilon/(1-\varepsilon),\,(1-\varepsilon)/\varepsilon]}(\delta).
  \end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Block positivity implies $\|S_A^{-1/2} X S_B^{-1/2}\| \le 1$ and $\|(1-S_A)^{-1/2} X (1-S_B)^{-1/2}\| \le 1$ on $\Pi_\varepsilon$. The holomorphic strip function
\begin{equation}\label{eq:three-line}
  \mathcal{G}(z_{\mathrm{c}}) = \Pi^A_\varepsilon S_A^{-z_{\mathrm{c}}/2}(1-S_A)^{-(1-z_{\mathrm{c}})/2} X S_B^{-z_{\mathrm{c}}/2}(1-S_B)^{-(1-z_{\mathrm{c}})/2} \Pi^B_\varepsilon
\end{equation}
satisfies $\|\mathcal{G}(z_{\mathrm{c}})\| \le 1$ on $\operatorname{Re} z_{\mathrm{c}} = 0, 1$, so Hadamard's three-line theorem gives $\|\Pi^A_\varepsilon \hat{C}\Pi^B_\varepsilon\| = \|\mathcal{G}(\tfrac{1}{2})\| \le 1$. Letting $\varepsilon \downarrow 0$ yields a unique contraction.

(b) In both settings $S_O(1-S_O) = \tfrac{1}{4}(1+\hat{R}_O^2)$ (CCR) or $\tfrac{1}{4}(1+\Sigma_O^2)$ (CAR), so the two factors of $\sqrt{2}$ from $(S_O(1-S_O))^{-1/4}$ cancel the factor $\tfrac{1}{2}$ in $X$.

(c) Setting $A_H := \mathfrak{s}_H(1+\delta_H)^{-1}$, one has $\mathfrak{s}_H(1+\mathfrak{s}_H)v = (1+\mathfrak{s}_H)v$, while for $h \in H$, $\mathfrak{s}_H(1+\delta_H)^{-1}h = \delta_H(1+\delta_H)^{-1}h$ (since $j_H\delta_H j_H = \delta_H^{-1}$), so $E_H h = h$. Moreover $A_H = j_H \delta_H^{1/2}(1+\delta_H)^{-1}$ is symmetric for $\mathrm{Re}\langle\cdot,\cdot\rangle$ and antilinear, giving $\tfrac{1}{2}(E_H - iE_H i) = (1+\delta_H)^{-1}$. In both CAR and CCR Fock vacua, $V_O S_O V_O^* = (1+\delta_{H_O})^{-1}$, $S_A(1-S_A) = V_A^* \delta_A(1+\delta_A)^{-2} V_A$, and $X = S_A^{1/2} V_A^* V_B S_B^{1/2}$; the factors $(1+\delta)^{-1/2}$ cancel and leave Eq.~\eqref{eq:chat-modular}.
\end{proof}

\subsection{Bosonic (CCR) determinant formula}

For bosonic Gaussian states, the singular values of $\hat{C}_{\mathrm{CCR}}$ determine $\chi^2_{1/2}$ in closed form and yield a continuum Fredholm-determinant bound.

\begin{theorem}[Bosonic quasi-free $\chi^2_{1/2}$ and continuum bound]
\label{thm:bosonic-chi2}
\leavevmode
\begin{enumerate}[leftmargin=*,label=(\roman*)]
  \item (\emph{Finite modes.}) Let $\rho$ be a finite-mode zero-mean bosonic Gaussian state on $A \cup B$ such that $\tau = \rho_A \otimes \rho_B$ is faithful (all symplectic eigenvalues $\nu_j > 1$). Let $\{\sigma_j\}$ be the singular values of $\hat{C} = \hat{C}_{\mathrm{CCR}}$ counted with multiplicity ($\sigma_j \in [0,1]$ by Lemma~\ref{lem:unified-chat}(a)). Then in $[0,\infty]$,
  \begin{equation}\label{eq:bosonic-chi2}
    \chi^2_{1/2}(\rho, \tau) := \sum_{i,j} \frac{|\langle e_i, (\rho-\tau) e_j\rangle|^2}{\sqrt{t_i t_j}} = \sum_{k=1}^\infty h_k(\sigma^2) = \det(1 - \hat{C}^{\mathsf T}\hat{C})^{-1} - 1,
  \end{equation}
  where $\{e_i\}$ is a $\tau$-eigenbasis with eigenvalues $t_i > 0$, $h_k$ is the complete homogeneous symmetric polynomial of degree $k$, and the right-hand side is $+\infty$ if any $\sigma_j = 1$. Consequently,
  \begin{equation}\label{eq:bosonic-dpi}
    D(\rho \| \tau) \le \ln\bigl(1 + \chi^2_{1/2}(\rho, \tau)\bigr) = -\ln\det(1 - \hat{C}^{\mathsf T}\hat{C}).
  \end{equation}
  \item (\emph{Continuum.}) Let $H_A, H_B \subset \cH_1$ be standard subspaces of a separable complex Hilbert space with $H_B \subset H_A'$ and such that $\delta_A, \delta_B$ have no eigenvalue $1$. For the Fock vacuum $\omega$ on $W_{\mathrm{CCR}}(H_A \oplus H_B)$ and $\tau = \omega_A \otimes \omega_B$,
  \begin{equation}\label{eq:bosonic-cont}
    I(A{:}B) = D(\omega \| \tau) \le \sup_{\varepsilon > 0}\bigl[-\ln\det(1 - \hat{C}_\varepsilon^*\hat{C}_\varepsilon)\bigr] = -\ln\det(1 - \hat{C}^*\hat{C}) \in [0,\infty].
  \end{equation}
\end{enumerate}
\end{theorem}

\paragraph{Physical interpretation.}
For bosonic Gaussian states, the symmetric half-metric chi-squared divergence is controlled by the bosonic Fredholm determinant of the weighted cross-covariance, whose poles occur precisely when a singular value reaches $1$ (maximal entanglement between subsystems).

\paragraph{Proof mechanism.}
Local metaplectic reduction diagonalizes the marginal product state; $\tau$-Wick orthogonality and Isserlis' theorem turn the Parseval sum into permanent norms of $\mathrm{Sym}^k C$, which resum to $\det(1 - \hat{C}^{\mathsf T}\hat{C})^{-1}$.

\begin{proof}
(i) Local metaplectic unitaries reduce $\tau$ to $\bigotimes_i \mathrm{th}(n_i) \otimes \bigotimes_j \mathrm{th}(m_j)$ with thermal occupations $n_i, m_j > 0$. Setting $\alpha_u \in \{a_i, a_i^\dagger\}$, $\beta_v \in \{b_j, b_j^\dagger\}$, and $w_u = (n_u(n_u+1))^{1/2}$, $\hat{C}$ shares the singular values of $C_{uv} = \rho(\alpha_u\beta_v) w_u^{-1/2} w_v^{-1/2}$. With $\langle Y, Y'\rangle_{1/2} = \Tr(\tau^{1/2} Y^* \tau^{1/2} Y')$, define the $\tau$-Wick monomials
\begin{equation}\label{eq:wick-gen}
  :\!e^{\zeta_+ a^\dagger + \zeta_- a}\!:_\tau := e^{\zeta_+ a^\dagger} e^{\zeta_- a} e^{-n\zeta_+\zeta_-}, \qquad
  W_{p,q} := \partial_{\zeta_+}^p \partial_{\zeta_-}^q\big|_0 :\!e^{\zeta_+ a^\dagger + \zeta_- a}\!:_\tau,
\end{equation}
and multi-mode products $W_r$ indexed by multi-indices $r = (r_u)$ on the signed mode labels ($|r| := \sum_u r_u$, $r! := \prod_u r_u!$). Using $\tau^{1/2}a^\dagger\tau^{-1/2} = (n/(n+1))^{1/2}a^\dagger$ and $\tau(e^{\alpha a^\dagger} e^{\beta a}) = e^{n\alpha\beta}$, one obtains
\begin{equation}\label{eq:wick-orth}
  \tau\bigl(:\!e^{\zeta_+ a^\dagger + \zeta_- a}\!:_\tau :\!e^{\zeta'_+ a^\dagger + \zeta'_- a}\!:_\tau\bigr) = \exp\bigl((1+n)\zeta_-\zeta'_+ + n\zeta_+\zeta'_-\bigr),
\end{equation}
so $\langle W_r, W_{r'}\rangle_{1/2} = \delta_{r,r'} r! \prod_u w_u^{r_u}$. By Isserlis' theorem and equality of marginals, any linear form $\Phi_{\mathrm{lin}} = \sum c_u \alpha_u + \sum d_v \beta_v$ obeys $\rho(:\!e^{\Phi_{\mathrm{lin}}}\!:_\tau) = \exp(\sum_{u,v} c_u d_v \rho(\alpha_u\beta_v))$, yielding $\rho(W_r W_t) = \delta_{|r|,|t|}\perm X_{\mathrm{cov}}[r,t]$, where $X_{\mathrm{cov}}[r,t]$ repeats row $u$ of $(X_{\mathrm{cov}})_{uv} := \rho(\alpha_u\beta_v)$ $r_u$ times and column $v$ $t_v$ times.

Parseval's identity $\chi^2_{1/2}(\rho,\tau) + 1 = \sum_r |\rho(W_r)|^2 / \|W_r\|_{1/2}^2$ holds in $[0,\infty]$. Indeed, for $\widetilde{\rho}_{ij} = \rho_{ij}(t_i t_j)^{-1/4}$ and $\iota(Y) = \tau^{1/4}Y\tau^{1/4}$, Bessel's inequality gives ``$\ge$''. Conversely, when the series is finite, $\rho' = \tau^{1/4}\bigl(\sum_r \rho(W_r^*)\|W_r\|_{1/2}^{-2}\iota(W_r)\bigr)\tau^{1/4}$ is trace class and matches $\rho$ on all Weyl operators (since the $\tau$-Wick series of $(\Phi_{\mathrm{lin}})^k/k!$ converges absolutely in $\|\cdot\|_{1/2}$), so $\rho' = \rho$ by irreducibility. Multilinearity of the permanent on the repeated-index submatrices $C[r,t]$ then gives
\begin{equation}\label{eq:perm-det}
  \chi^2_{1/2}(\rho,\tau) + 1 = \sum_{k=0}^\infty \sum_{|r|=|t|=k} \frac{|\perm C[r,t]|^2}{r!\,t!}
  = \sum_{k=0}^\infty \|\mathrm{Sym}^k C\|_{\HS}^2 = \sum_{k=0}^\infty h_k(\sigma^2) = \det(1 - \hat{C}^{\mathsf T}\hat{C})^{-1}.
\end{equation}
Compressing onto total photon-number cutoffs $P_L$ ($\mathcal{M}_L = B(P_L\cH)\oplus\C(1-P_L)$), \cite[Theorems~5 and~7]{MullerLennert2013} and Cauchy--Schwarz give $D(\rho|_{\mathcal{M}_L}\|\tau|_{\mathcal{M}_L}) \le \ln(1 + \chi^2_{1/2}(\rho,\tau))$; lower semicontinuity~\cite[Theorem~3.9(1)]{Araki1977} as $L \to \infty$ proves Eq.~\eqref{eq:bosonic-dpi}.

(ii) In $\pi = \pi_\omega \oplus \pi_\tau$, choose finite-dimensional symplectic subspaces $V_k = V_{A,k}\oplus V_{B,k} \uparrow H_{A,\varepsilon}\oplus H_{B,\varepsilon}$ ($H_{A,\varepsilon} = \Ran(\Pi^A_\varepsilon)\cap H_A$ is symplectic since $\delta_A$ has no eigenvalue~$1$). If $\hat{C}_\varepsilon$ is Hilbert--Schmidt, $\hat{C}_k \to \hat{C}_\varepsilon$ in Hilbert--Schmidt norm and $\hat{C}_k^*\hat{C}_k \to \hat{C}_\varepsilon^*\hat{C}_\varepsilon$ in trace norm, so the Fredholm determinant converges (if $\hat{C}_\varepsilon$ fails to be Hilbert--Schmidt, then $\|\hat{C}_k\|_{\HS}\to\infty$ and $-\ln\det(1-\hat{C}_k^*\hat{C}_k)\ge \|\hat{C}_k\|_{\HS}^2 \to\infty$). Applying~\cite[Theorem~3.9(1)]{Araki1977} as $k\to\infty$ and then $\varepsilon\downarrow 0$ completes part~(ii).
\end{proof}

\begin{remark}[Chiral $U(1)$ current net]
For the chiral $U(1)$ current net, $L_0$ has spectrum $\{1,2,3,\dots\}$ with multiplicity~$1$, and Theorem~\ref{thm:bosonic-chi2}(ii) gives $I(x) \le -\sum_{n\ge 1}\ln(1 - q^{2n}) \le q^2/(1-q^2)^2 = x^2/(16(1-x))$ for $x = 4q/(1+q)^2$ ($q = e^{-s}$), matching the partition-function scaling of~\cite[Theorem~1.1]{Xu2026}.
\end{remark}

\subsection{Fermionic (CAR) even determinant formula and counterexample}

Let $\rho$ be a finite-mode zero-mean fermionic quasi-free state on $A \cup B$ ($n_A + n_B$ complex modes, Majorana generators $m_a$ with $\{m_a,m_b\} = 2\delta_{ab}$ and $\langle m_a m_b\rangle = \delta_{ab} + i\Sigma_{ab}$), with faithful marginal product $\tau = \rho_A \otimes \rho_B$. Let $P_A = \prod_{k=1}^{n_A} (-im_{2k-1}m_{2k})$ be the $A$-parity operator and set $\bar{\rho} := \tfrac{1}{2}(\rho + P_A \rho P_A)$. Since $\rho$ is even, two applications of relative-entropy monotonicity give
\begin{equation}\label{eq:even-clamp}
  I_{\even}(A{:}B) := I(\cA_{\even}{:}\cB_{\even}) = I(\cA_{\even}{:}\cB) = D(\bar{\rho}\|\tau).
\end{equation}
The Bogoliubov--Kubo--Mori (BKM) chi-squared divergence is defined for $\Delta\rho := \bar{\rho} - \tau$ by
\begin{equation}\label{eq:bkm-def}
  \chi^2_{\BKM}(\bar{\rho},\tau) := \Tr\!\left[(\Delta\rho)\int_0^\infty (\tau + t)^{-1}(\Delta\rho)(\tau + t)^{-1}\,\dd t\right].
\end{equation}
Operator concavity of $\ln$ gives $\ln\bar{\rho} \le \ln\tau + \mathrm{D}\ln_\tau(\Delta\rho)$ for $\bar{\rho} > 0$; tracing against $\bar{\rho}$ and subtracting $\Tr[\tau\,\mathrm{D}\ln_\tau(\Delta\rho)] = 0$ yields $D(\bar{\rho}\|\tau) \le \chi^2_{\BKM}(\bar{\rho},\tau)$ (extending to singular $\bar{\rho}$ via $\bar{\rho}_\varepsilon = (1-\varepsilon)\bar{\rho} + \varepsilon\tau$).

In the complex Williamson basis of $\tau_A$ and $\tau_B$ with occupations $n_i = (1-\nu_i)/2$, $m_k = (1-\mu_k)/2$ and modular energies $\varepsilon^A_i = \ln\frac{1-n_i}{n_i}$, $\varepsilon^B_k = \ln\frac{1-m_k}{m_k}$, set $C^{\alpha\beta}_{ik} = \langle a_i^\alpha b_k^\beta\rangle$ ($a_i^+ = a_i^\dagger, a_i^- = a_i$) and $\hat{C}^{\alpha\beta}_{ik} = C^{\alpha\beta}_{ik}(n_i(1-n_i))^{-1/4}(m_k(1-m_k))^{-1/4}$. By Lemma~\ref{lem:unified-chat}(b), $\hat{C}$ has the same singular values $\{\sigma_j\}$ as $\hat{C}_{\mathrm{CAR}}$. For index sets $\mathcal{I}, \mathcal{J}$, write $E_{\mathcal{I}} = \sum_{(i,\alpha)\in \mathcal{I}}\alpha\varepsilon^A_i$, $E_{\mathcal{J}} = \sum_{(k,\beta)\in \mathcal{J}}\beta\varepsilon^B_k$, and $\vartheta_{\BKM}(\varpi) := \frac{\varpi/2}{\sinh(\varpi/2)} \in (0,1]$. Define the elementary symmetric invariants
\begin{equation}\label{eq:sym-inv}
  M^2 := \|\hat{C}\|_{\HS}^2 = \sum_j \sigma_j^2, \qquad
  Q_{1/2} := e_2(\sigma^2) = \sum_{|\mathcal{I}|=|\mathcal{J}|=2} |\det \hat{C}_{\mathcal{I},\mathcal{J}}|^2, \qquad
  \Phi(\hat{C}) := \sum_{k\ge 1} e_{2k}(\sigma^2).
\end{equation}
Here $M^2$ controls the full field net, $Q_{1/2}$ captures the leading even-parity $(2,2)$ sector, and $\Phi(\hat{C})$ sums all even-degree sectors.

\begin{theorem}[Fermionic even $\chi^2_{1/2}$ determinant and elementary symmetric chain]
\label{thm:fermionic-g1}
\leavevmode
\begin{enumerate}[leftmargin=*,label=(\roman*)]
  \item (\emph{Finite modes.}) For every finite-mode zero-mean fermionic quasi-free state $\rho$ with faithful marginal product $\tau = \rho_A \otimes \rho_B$,
  \begin{subequations}\label{eq:t1-eqs}
  \begin{align}
    \chi^2_{\BKM}(\bar{\rho}, \tau) &= \sum_{k\ge 1} \sum_{|\mathcal{I}|=|\mathcal{J}|=2k} |\det \hat{C}_{\mathcal{I},\mathcal{J}}|^2\,\vartheta_{\BKM}(E_{\mathcal{I}} + E_{\mathcal{J}}), \label{eq:t1-bkm} \\
    \chi^2_{1/2}(\bar{\rho}, \tau) &= \sum_{k\ge 1} \sum_{|\mathcal{I}|=|\mathcal{J}|=2k} |\det \hat{C}_{\mathcal{I},\mathcal{J}}|^2 = \Phi(\hat{C}) = \tfrac{1}{2}\bigl[\det(1+\hat{C}^*\hat{C}) + \det(1-\hat{C}^*\hat{C})\bigr] - 1, \label{eq:t1-half}
  \end{align}
  \end{subequations}
  while unclamped $\chi^2_{1/2}(\rho,\tau) = \det(1+\hat{C}^*\hat{C}) - 1$. Furthermore,
  \begin{equation}\label{eq:g1-chain}
    I_{\even}(A{:}B) = D(\bar{\rho}\|\tau) \le \chi^2_{\BKM}(\bar{\rho},\tau) \le \Phi(\hat{C}) \le \cosh\sqrt{2Q_{1/2}} - 1 \le \cosh M^2 - 1.
  \end{equation}
  \item (\emph{Continuum.}) Let $\cK = \cK_A \oplus \cK_B$ be a $\Gamma$-invariant orthogonal decomposition and $\omega$ a quasi-free state on $\mathrm{CAR}(\cK)$ such that $S_A, S_B$ have no eigenvalues $0,1$. Define the monotone suprema $\Phi^\infty = \sup_\varepsilon \Phi(\hat{C}_\varepsilon)$, $Q^\infty_{1/2} = \sup_\varepsilon \|\Lambda^2 \hat{C}_\varepsilon\|_{\HS}^2$, and $M_\infty^2 = \sup_\varepsilon \|\hat{C}_\varepsilon\|_{\HS}^2$ in $[0,\infty]$. For $\bar{\omega} := \tfrac{1}{2}(\omega + \omega\circ(\alpha_A\otimes\id))$,
  \begin{equation}\label{eq:g1-cont}
    D(\bar{\omega}\|\tau) \le \Phi^\infty \le \cosh\sqrt{2Q^\infty_{1/2}} - 1 \le \cosh M_\infty^2 - 1.
  \end{equation}
\end{enumerate}
\end{theorem}

\paragraph{Physical interpretation.}
Parity clamping annihilates every odd-degree sector of the Fredholm determinant $\det(1 + \hat{C}^*\hat{C}) - 1$. Because the leading remaining term is $Q_{1/2} = e_2(\sigma^2) = O(M^4)$, bounding $M_\infty^2$ by $O(e^{-2md})$ automatically upgrades even-subnet mutual information decay to $O(e^{-4md})$ via $\cosh M_\infty^2 - 1$.

\paragraph{Proof mechanism.}
Expanding $\Delta\rho$ in modular eigenoperators diagonalizes both the Kubo--Mori and half-metric inner products; Wick inclusion--exclusion isolates cross-region determinants, Cauchy--Binet identifies them with $e_{2k}(\sigma^2)$, and the multinomial bound $e_{2k} \le \frac{2^k}{(2k)!} e_2^k$ sums to $\cosh\sqrt{2Q_{1/2}} - 1$. Araki's AF monotone convergence extends the chain to the continuum.

\begin{proof}
(i) On each $A$-mode $i$, take $e_i^{(0)} = 1$, $e_i^{(+)} = a_i^\dagger$, $e_i^{(-)} = a_i$, $e_i^{(2)} = a_i^\dagger a_i - n_i$; products $E^A_\mu = \prod_i e_i^{(\mu_i)}$ (and similarly $E^B_\nu$ on $\cB$) form modular eigenoperators ($\tau E^A_\mu \tau^{-1} = e^{-E_{\mathcal{I}}} E^A_\mu$) pairwise orthogonal under both $\langle Y_1,Y_2\rangle_{\mathrm{KM}} = \int_0^1 \Tr(Y_1^*\tau^t Y_2\tau^{1-t})\,\dd t$ and $\langle Y_1,Y_2\rangle_{1/2}$, obeying $\|E^A_\mu E^B_\nu\|_{1/2}^2 = \vartheta_{\BKM}(E_{\mathrm{tot}})\|E^A_\mu E^B_\nu\|_{\mathrm{KM}}^2$ ($E_{\mathrm{tot}} := E_{\mathcal{I}} + E_{\mathcal{J}}$) and
\begin{equation}\label{eq:km-norm}
  \|E^A_\mu E^B_\nu\|_{\mathrm{KM}}^2 = \frac{1-e^{-E_{\mathrm{tot}}}}{E_{\mathrm{tot}}} \prod w_{\mathrm{KM}},
\end{equation}
with $w_{\mathrm{KM}}(+) = 1-n$, $w_{\mathrm{KM}}(-) = n$, and $w_{\mathrm{KM}}(2) = n(1-n)$. Parity clamping and evenness of $\rho$ eliminate odd-degree sectors, while Wick inclusion--exclusion cancels intra-region pairings, yielding $\Tr((\Delta\rho)E^A_\mu E^B_\nu) = \pm\det C_{\mathcal{I},\mathcal{J}}$ for $|\mathcal{I}| = |\mathcal{J}| = 2k$. Distributing $(n(1-n))^{-1/2}$ onto rows and columns gives Eqs.~\eqref{eq:t1-bkm}--\eqref{eq:t1-half} by Cauchy--Binet and $\tfrac{1}{2}[\prod(1+\sigma_j^2)+\prod(1-\sigma_j^2)] - 1 = \sum_{k\ge 1} e_{2k}(\sigma^2)$. For Eq.~\eqref{eq:g1-chain}, $\vartheta_{\BKM} \le 1$ gives $\chi^2_{\BKM} \le \Phi$, while $e_{2k}(\sigma^2) \le \frac{2^k}{(2k)!} e_2(\sigma^2)^k$ yields
\begin{equation}\label{eq:cosh-bound}
  \Phi(\hat{C}) = \sum_{k\ge 1} e_{2k}(\sigma^2) \le \sum_{k\ge 1} \frac{(2Q_{1/2})^k}{(2k)!} = \cosh\sqrt{2Q_{1/2}} - 1,
\end{equation}
and $2Q_{1/2} \le M^4$ yields the last inequality.

(ii) Approximate $\cK_\varepsilon = \Ran(\Pi^A_\varepsilon\oplus\Pi^B_\varepsilon)$ by finite-dimensional $\Gamma$-invariant block subspaces $V_k \uparrow \cK_\varepsilon$, and pass to the limit via trace-norm continuity of the Fredholm determinants and Araki's AF monotone convergence~\cite[Theorem~3.9(2)]{Araki1977}. Exhausting $\cK$ by nested finite-dimensional subspaces $W_j \subset \cK_{\varepsilon_j}$ as $\varepsilon_j \downarrow 0$ completes the bound (if some $\hat{C}_\varepsilon$ is not Hilbert--Schmidt, then $Q^\infty_{1/2} = \Phi^\infty = \infty$).
\end{proof}

One might ask whether $I_{\even}$ can be controlled purely by the one-sided field-net operator $W = S_A^{-1/4} X S_B^{-1/4}$ via $\|\Lambda^2 W\|_{\HS}^2$, $N^4$ ($N^2 := \|W\|_{\HS}^2$), or $I_{\field}^{1+\eta_0}$ ($\eta_0 > 0$). The next proposition rules out all three bounds already for one mode per side.

\begin{proposition}[Near-pure pairing counterexample]
\label{prop:f1f-ce}
For $n_A = n_B = 1$, consider the real skew-symmetric covariance
\begin{equation}\label{eq:f1f-ce-gamma}
\begin{aligned}
  \Sigma &= \begin{pmatrix} \nu J & Y \\ -Y^{\mathsf T} & \nu J \end{pmatrix}, &
  J &= \begin{pmatrix} 0 & 1 \\ -1 & 0 \end{pmatrix}, \\
  Y &= r_0\,\mathrm{diag}(1,-1), &
  0 &< \nu < 1, \quad 0 \le r_0 \le \sqrt{1-\nu^2}.
\end{aligned}
\end{equation}
Set $p_{\mathrm{odd}} = (1-\nu)/2 \in (0, \tfrac{1}{2})$. Then:
\begin{enumerate}[leftmargin=*,label=(\alph*)]
  \item $\Sigma$ defines a valid quasi-free state ($i\Sigma$ has eigenvalues $\pm\sqrt{\nu^2+r_0^2}$, each of multiplicity~$2$), and $W = S_A^{-1/4} X S_B^{-1/4}$ has two equal singular values $r_0/\bigl(\sqrt{2}(1-\nu^2)^{1/4}\bigr)$, giving $N^2 = r_0^2/\sqrt{1-\nu^2}$ and $\|\Lambda^2 W\|_{\HS}^2 = r_0^4/(4(1-\nu^2))$.
  \item The even algebra on one mode is commutative, spanned by $\{1, p_A\}$, so $I_{\even}$ equals the classical mutual information of $(p_A, p_B)$ with marginal $\Pr(p_A = -1) = \Pr(p_B = -1) = p_{\mathrm{odd}}$ and correlation $r_{\mathrm{par}} = r_0^2/(1-\nu^2)$: $P_{11} = p_{\mathrm{odd}}^2 + r_{\mathrm{par}} p_{\mathrm{odd}}(1-p_{\mathrm{odd}})$, $P_{10} = P_{01} = p_{\mathrm{odd}}(1-p_{\mathrm{odd}})(1-r_{\mathrm{par}})$, and $P_{00} = (1-p_{\mathrm{odd}})^2 + r_{\mathrm{par}} p_{\mathrm{odd}}(1-p_{\mathrm{odd}})$.
  \item Taking $r_0^2 = \theta p_{\mathrm{odd}}(1-\nu^2)$ for fixed $\theta \in (0,1]$ yields $N^2 \sim 2\theta p_{\mathrm{odd}}^{3/2}$, $\|\Lambda^2 W\|_{\HS}^2 \sim \theta^2 p_{\mathrm{odd}}^3$, and $I_{\even}/p_{\mathrm{odd}}^2 \to g(\theta) := (1+\theta)\ln(1+\theta) - \theta > 0$ as $p_{\mathrm{odd}}\downarrow 0$. Hence
  \begin{equation}\label{eq:f1f-ce-ratios}
    p_{\mathrm{odd}}\,\frac{I_{\even}}{\|\Lambda^2 W\|_{\HS}^2} \to \frac{g(\theta)}{\theta^2}, \qquad
    p_{\mathrm{odd}}\,\frac{I_{\even}}{N^4} \to \frac{g(\theta)}{4\theta^2}, \qquad
    \frac{I_{\even}}{I_{\field}^2} \ge \frac{I_{\even}}{4N^4} \to \infty.
  \end{equation}
  \item At the pure boundary $r_0 = \sqrt{1-\nu^2}$ ($r_{\mathrm{par}} = 1$), $I_{\field} = 2H_{\mathrm{bin}}(p_{\mathrm{odd}})$ and $I_{\even} = H_{\mathrm{bin}}(p_{\mathrm{odd}}) = \tfrac{1}{2}I_{\field}$ with $H_{\mathrm{bin}}(p) := -p\ln p - (1-p)\ln(1-p) \to 0$, ruling out any universal bound $I_{\even} \le C I_{\field}^{1+\eta_0}$ ($\eta_0 > 0$).
\end{enumerate}
\end{proposition}

\begin{proof}
(a) In the $iJ$-eigenbasis $e_\pm = (1,\pm i)/\sqrt{2}$, $i\Sigma$ splits into two $2\times 2$ blocks with eigenvalues $\pm\sqrt{\nu^2+r_0^2}$. Since $S_A$ has eigenvalues $(1\pm\nu)/2$ and $X = \tfrac{i}{2}Y$ swaps $e_\pm$, each nonzero entry of $W$ has modulus $r_0/\bigl(\sqrt{2}(1-\nu^2)^{1/4}\bigr)$.

(b) Wick evaluation gives $\mathrm{Cov}(p_A,p_B) = r_0^2$ and $\mathrm{Var}(p_A) = \mathrm{Var}(p_B) = 1 - \nu^2 = 4p_{\mathrm{odd}}(1-p_{\mathrm{odd}})$, yielding the stated joint distribution.

(c) Expanding $\sum_{x,y} P_{xy}\ln\frac{P_{xy}}{P_x P_y}$ with $r_{\mathrm{par}} = \theta p_{\mathrm{odd}}$ gives $I_{\even} = p_{\mathrm{odd}}^2\bigl((1+\theta)\ln(1+\theta)-\theta\bigr) + O(p_{\mathrm{odd}}^3)$, while $1 - \nu^2 = 4p_{\mathrm{odd}} - 4p_{\mathrm{odd}}^2$ yields $N^2 \sim 2\theta p_{\mathrm{odd}}^{3/2}$ and $\|\Lambda^2 W\|_{\HS}^2 \sim \theta^2 p_{\mathrm{odd}}^3$. The bound $I_{\field} \le 2N^2$ is the finite-dimensional case of Lemma~\ref{lem:f1d-quad} below.

(d) At $r_0 = \sqrt{1-\nu^2}$, all eigenvalues of $i\Sigma$ equal $\pm 1$, so the state is pure, $I_{\field} = 2H_{\mathrm{bin}}(p_{\mathrm{odd}})$, and $p_A = p_B$ almost surely gives $I_{\even} = H_{\mathrm{bin}}(p_{\mathrm{odd}})$.
\end{proof}

One-sided $S^{-1/4}$ weighting amplifies near-pure modes only as $(1-\nu^2)^{-1/4}$ instead of $(1-\nu^2)^{-1}$. Likewise, writing $\chi^2_{(2)} := \sum_{|\mathcal{I}|=|\mathcal{J}|=2} |\det\hat{C}_{\mathcal{I},\mathcal{J}}|^2\vartheta_{\BKM}(E_{\mathcal{I}}+E_{\mathcal{J}})$ for the leading $(2,2)$-sector BKM invariant of Eq.~\eqref{eq:t1-bkm}, a naive truncation bound $\chi^2_{\BKM} - \chi^2_{(2)} \le C(\chi^2_{(2)})^2$ fails on four-pair modes with asymmetric frequencies ($\varepsilon^A_1 = 3\varpi_0, \varepsilon^A_{2,3,4} = \varpi_0$). Passing to the two-sided weighted invariant $Q_{1/2}$ of Theorem~\ref{thm:fermionic-g1} avoids both obstructions.

\section{Continuum \texorpdfstring{$\mathbb{Z}_2$}{Z2}-even Majorana subnets: half-line divergence and conformal doubling}
\label{sec:continuum-even}

\subsection{Setup and rapidity representation}

For the $1{+}1$-dimensional massive free Majorana field ($m > 0$) in the self-dual CAR description, let $\cK = L^2(\R, \C^2)$ carry componentwise complex conjugation $\Gamma$. In momentum space with Pauli matrices $\sigma^y, \sigma^z$, the single-particle Dirac Hamiltonian is $h(p) = p\sigma^z + m\sigma^y$ with energy $\varepsilon(p) = \sqrt{p^2+m^2}$ and positive-energy projection $P(p) = \tfrac{1}{2}(1 + h(p)/\varepsilon(p))$. For $x \neq y$ with $r = x - y$ and $c_m := m/(2\pi)$, the equal-time two-point kernel of the real Majorana spinor components $(\psi_1, \psi_2)$ reads
\begin{subequations}\label{eq:maj-2pt}
\begin{align}
  \langle \psi_1(x)\psi_1(y)\rangle &= -\langle \psi_2(x)\psi_2(y)\rangle = i c_m\, K_1(m|r|)\sgn r, \label{eq:maj-2pt-diag}\\
  \langle \psi_1(x)\psi_2(y)\rangle &= -\langle \psi_2(x)\psi_1(y)\rangle = -i c_m\, K_0(m|r|), \label{eq:maj-2pt-off}
\end{align}
\end{subequations}
where $K_\nu$ is the modified Bessel function of the second kind. Introduce the rapidity map $\Upsilon : \cK \to L^2(\R,\dd\theta)$ by $(\Upsilon f)(\theta) = \sqrt{\frac{m}{4\pi}}\sum_{a=1}^2 v_a(\theta)\hat{f}_a(m\sinh\theta)$, where $v(\theta) = (e^{\theta/2}, -ie^{-\theta/2})$ and $\hat{f}(p) = \int_\R f(x)e^{-ipx}\,\dd x$. Then $\Upsilon^*\Upsilon = P$, spatial translation $U(a)$ acts as multiplication by $e^{-ima\sinh\theta}$, and $\Gamma$-real test functions obey $(\Upsilon f)(\theta+i\pi) = i\overline{(\Upsilon f)(\theta)}$. On the facing half-lines $L = (-\infty,0]$ and $R_d = [d,\infty)$ with rapidity-conjugate generator $\hat{k} = -i\,\dd/\dd\theta$, the Bisognano--Wichmann theorem gives $\delta_{H_L} = e^{-2\pi\hat{k}}$ and $\delta_{H_{R_d}} = U(d)e^{2\pi\hat{k}}U(d)^*$, while $S_O = E_O P E_O$ has no eigenvalues $0$ or $1$ for any interval or half-line $O$ ($E_O$ denoting spatial indicator multiplication). Shifting the contour $\theta \to \theta - i\pi/2$ expresses the $\hat{k}$-representation matrix kernel of $U(d)$ as
\begin{equation}\label{eq:u-kernel}
  u(k, k') = \frac{1}{2\pi}\int_{-\infty}^\infty e^{-i(k-k')\theta - imd\sinh\theta}\,\dd\theta = \frac{1}{\pi}\,e^{-\pi(k-k')/2} K_{i(k-k')}(md),
\end{equation}
where $k, k' \in \R$ are modular-frequency spectral variables. In particular, conjugating $u(k,k')$ by the quarter-power modular weights $e^{\pi k/2}$ and $e^{-\pi k'/2}$ cancels the exponential prefactor and leaves a real symmetric Bessel difference kernel.

\subsection{Half-line divergence of every Petz monotone \texorpdfstring{$\chi^2_f$}{chi2-f}}

A Petz monotone metric function is an operator monotone function $f : (0,\infty) \to (0,\infty)$ satisfying $f(1) = 1$ and $x f(1/x) = f(x)$ (including $f_{\BKM}(x) = (x-1)/\ln x$ and $f_{1/2}(x) = \sqrt{x}$). Define its modular damping factor by
\begin{equation}\label{eq:psif-def}
  \vartheta_f(\varpi) := \frac{e^{-\varpi/2}}{f(e^{-\varpi})},
\end{equation}
which is continuous, even, strictly positive, and equals $1$ at $\varpi = 0$ (recovering $\vartheta_{f_{\BKM}} = \vartheta_{\BKM}$). As in Theorem~\ref{thm:fermionic-g1}(i), in finite dimensions
\begin{equation}\label{eq:chif-even}
  \chi^2_f(\bar{\rho}, \tau) = \sum_{k\ge 1} \sum_{|\mathcal{I}|=|\mathcal{J}|=2k} |\det \hat{C}_{\mathcal{I},\mathcal{J}}|^2\,\vartheta_f(E_{\mathcal{I}} + E_{\mathcal{J}}),
\end{equation}
with $\chi^2_f(\rho,\tau) \ge \chi^2_f(\bar{\rho},\tau)$.

\begin{theorem}[Half-line UV divergence of Petz monotone $\chi^2_f$ metrics]
\label{thm:g2-divergence}
For the massive $1{+}1$-dimensional free Majorana field ($m > 0$) on half-lines $L = (-\infty, 0]$ and $R_d = [d, \infty)$, let $z = md > 0$ and let the spectral cutoff $\mathbf{1}_\varepsilon$ correspond to $|k| \le K_c := \frac{1}{2\pi}\ln\frac{1-\varepsilon}{\varepsilon}$.
\begin{enumerate}[leftmargin=*,label=(\alph*)]
  \item $\hat{C}_\varepsilon$ is unitarily equivalent to $B_{K_c} := \mathbf{1}_{[-K_c,K_c]}(\hat{k})\, \mathsf{M}_z \,\mathbf{1}_{[-K_c,K_c]}(\hat{k})$, where $\mathsf{M}_z$ multiplies by $e^{-z\cosh\theta}$ on $L^2(\R,\dd\theta)$ (bounded with $\|\mathsf{M}_z\| = e^{-z}$, non-compact). In the $\hat{k}$-representation, $B_{K_c}$ has kernel $\pi^{-1} K_{i(k-k')}(z)$ on $L^2([-K_c,K_c],\dd k)$ with row and column frequencies $-2\pi k$ and $-2\pi k'$.
  \item The Hilbert--Schmidt norm squared satisfies
  \begin{equation}\label{eq:bk-hs}
    M^2_\varepsilon = \|B_{K_c}\|_{\HS}^2 = \frac{1}{\pi^2}\int_{-2K_c}^{2K_c} (2K_c - |q|)\,K_{iq}(z)^2\,\dd q \sim \frac{2K_c}{\pi}\,K_0(2z) \qquad (K_c\to\infty),
  \end{equation}
  so $M_\infty^2 = Q^\infty_{1/2} = \infty$.
  \item For every Petz monotone metric function $f$, both $\omega$ and $\bar{\omega}$ satisfy
  \begin{equation}\label{eq:chif-div}
    \sup_V \chi^2_f(\omega|_V, \tau|_V) = \sup_V \chi^2_f(\bar{\omega}|_V, \tau|_V) = +\infty,
  \end{equation}
  over finite-dimensional $\Gamma$-invariant block subspaces $V \subset \cK_L \oplus \cK_{R_d}$. For $\chi^2_{\BKM}$, the $(2,2)$-sector cutoff integral obeys $Q_{f_{\BKM},K_c} \ge \alpha_{\mathrm{div}}(z)K_c - C(z)$ with $\alpha_{\mathrm{div}}(z) > 0$.
  \item By contrast, the $(1,1)$-sector cutoff integral of the field-net $\chi^2_{\BKM}$ increases monotonically as $K_c \to \infty$ to $\tfrac{1}{4}K_0(2z)$.
\end{enumerate}
\end{theorem}

\paragraph{Physical interpretation.}
Pairs of modes at opposite modular rapidities $+P$ and $-P$ have zero total modular frequency, leaving $\vartheta_f(0) = 1$ completely undamped as the UV cutoff grows. Thus no half-line monotone $\chi^2_f$ metric bounds $I_{\even}$ on half-lines, explaining why the massive even-subnet problem must be formulated on bounded intervals (Open Problem~\ref{prob:g4}).

\paragraph{Proof mechanism.}
Equation~\eqref{eq:u-kernel} converts $\hat{C}_\varepsilon$ into a frequency-truncated Toeplitz operator with symbol $e^{-z\cosh\theta}$. The Bessel moment identity gives linear divergence in $K_c$ for $M^2_\varepsilon$. For $Q_{f,K_c}$, tiling the diagonal strip of opposite-rapidity boxes $\{k_1,k_1'\in[P,P+a],\, k_2,k_2'\in[-P-a,-P]\}$ keeps $\vartheta_f \ge \tfrac{1}{2}$ while contour-shifting suppresses cross-diagonal terms exponentially.

\begin{proof}
(a) By Lemma~\ref{lem:unified-chat}(c), $\delta_L^{-1/4} = e^{\pi\hat{k}/2}$ and $\delta_{R_d}^{-1/4} = U(d)e^{-\pi\hat{k}/2}U(d)^*$. Hence $\hat{C}_\varepsilon = V_L^* B_{K_c} U(d)^* V_{R_d}$, where
\begin{equation}\label{eq:bk-def}
  B_{K_c} = \mathbf{1}_{[-K_c,K_c]}(\hat{k})\, e^{\pi\hat{k}/2} U(d) e^{-\pi\hat{k}/2}\, \mathbf{1}_{[-K_c,K_c]}(\hat{k}).
\end{equation}
Equation~\eqref{eq:u-kernel} gives the kernel
\begin{equation}\label{eq:bk-kernel}
  e^{\pi k/2} u(k,k') e^{-\pi k'/2} = \frac{1}{\pi} K_{i(k-k')}(z) = \frac{1}{2\pi}\int_{-\infty}^\infty e^{-i(k-k')\theta} e^{-z\cosh\theta}\,\dd\theta,
\end{equation}
which equals $\mathbf{1}_{[-K_c,K_c]}(\hat{k})\mathsf{M}_z\mathbf{1}_{[-K_c,K_c]}(\hat{k})$; since $e^{-z\cosh\theta}$ is continuous and non-constant, $\mathsf{M}_z$ is non-compact.

(b) Substituting $q = k - k'$ into $\pi^{-2}\iint_{[-K_c,K_c]^2} K_{i(k-k')}(z)^2\,\dd k\,\dd k'$ and using $\int_\R K_{iq}(z)^2\,\dd q = \pi K_0(2z)$ (proved in Section~\ref{sec:massive}) yields $M^2_\varepsilon / (2K_c) \to \pi^{-1} K_0(2z)$. Monotonicity of $\sigma_1(B_{K_c}) > 0$ implies $e_2(\sigma^2) \ge \sigma_1^2(M^2_\varepsilon - \sigma_1^2) \to \infty$.

(c) For fixed $K_c$, finite-dimensional $\Gamma$-invariant block subspaces $V_j \uparrow \cK_\varepsilon$ yield $Q_f(\hat{C}_j) \to Q_{f,K_c}$, where
\begin{equation}\label{eq:qfk-int}
  Q_{f,K_c} = \frac{1}{4}\int_{[-K_c,K_c]^4} \Bigl|\det\!\bigl[\pi^{-1} K_{i(k_a - k'_b)}(z)\bigr]_{a,b=1,2}\Bigr|^2 \vartheta_f\!\bigl(2\pi(k_1 + k_2 + k'_1 + k'_2)\bigr)\,\dd k\,\dd k'.
\end{equation}
By continuity at $0$ ($K_0(z) > 0, \vartheta_f(0) = 1$), choose $a \in (0,\tfrac{1}{2}]$ so that $\vartheta_f(2\pi S_{\mathrm{freq}}) \ge \tfrac{1}{2}$ for $|S_{\mathrm{freq}}| \le 2a$ and $K_{iq}(z) \ge \tfrac{1}{2}K_0(z)$ for $|q| \le a$. On the disjoint boxes $\mathcal{Q}_P = \{k_1,k_1'\in[P,P+a],\, k_2,k_2'\in[-P-a,-P]\}$ ($P \in \{P_0, P_0+2a,\dots\} \cap [P_0, K_c-a]$), contour shifting gives $|K_{iq}(z)| \le e^{-|q|\alpha} K_0(z\cos\alpha)$ ($0 < \alpha < \pi/2$), bounding off-diagonal entries by $\beta(P) \to 0$. Choosing $P_0$ with $\beta(P_0)^2 \le K_0(z)^2/(8\pi^2)$ gives
\begin{equation}\label{eq:qfk-lb}
  Q_{f,K_c} \ge \sum_P \frac{a^4}{8}\left(\frac{K_0(z)^2}{8\pi^2}\right)^2 \ge \alpha_{\mathrm{div}}(z) K_c - C(z) \xrightarrow{K_c\to\infty} +\infty.
\end{equation}

(d) Substituting $q = k - k'$, $p_s = k + k'$ (Jacobian $\tfrac{1}{2}$) and applying monotone convergence gives
\begin{equation}\label{eq:bkm-11}
  \frac{1}{2\pi^2}\left(\int_{-\infty}^\infty K_{iq}(z)^2\,\dd q\right)\left(\int_{-\infty}^\infty \frac{\pi p_s}{\sinh(\pi p_s)}\,\dd p_s\right)
  = \frac{1}{2\pi^2}\cdot \pi K_0(2z) \cdot \frac{\pi}{2} = \frac{1}{4}K_0(2z). \qedhere
\end{equation}
\end{proof}

\subsection{Massless \texorpdfstring{$\mathbb{Z}_2$}{Z2}-even conformal nets: exponent quadrupling and doubling}

Restricting from half-lines to bounded intervals restores compactness in the massless limit and exposes a sharp contrast between one chiral copy and two opposite-chirality copies.

\begin{theorem}[Conformal exponent quadrupling and doubling for massless Majorana even subnets]
\label{thm:g5-conformal}
Let $A = (a-\alpha, a+\alpha)$ and $B = (b-\beta, b+\beta)$ be separated intervals with center separation $R = b - a > \alpha + \beta$ (distinct from the half-line $R_d$) and cross-ratio
\begin{equation}\label{eq:cross-ratio}
  x = \frac{4\alpha\beta}{R^2 - (\alpha-\beta)^2} = \mathrm{sech}^2(s/2), \qquad q = e^{-s}, \qquad x = \frac{4q}{(1+q)^2}.
\end{equation}
\begin{enumerate}[leftmargin=*,label=(\alph*)]
  \item (\emph{Chiral NS free Majorana $\Z_2$-even subnet.}) One has
  \begin{equation}\label{eq:g5-chiral-ub}
    I_{\even}(A{:}B) \le \Phi_\chi(x) := \frac{1}{2}\left[\prod_{n=0}^\infty (1 + q^{2n+1}) + \prod_{n=0}^\infty (1 - q^{2n+1})\right] - 1 = \frac{x^4}{256}\bigl(1 + O(x)\bigr),
  \end{equation}
  and as $(\alpha+\beta)/R \to 0$,
  \begin{equation}\label{eq:g5-chiral-lb}
    I_{\even}(A{:}B) \ge \frac{x^4}{288\pi^4}\Bigl(1 + O\!\bigl((\alpha+\beta)^2/R^2\bigr)\Bigr).
  \end{equation}
  \item (\emph{Two-dimensional massless free Majorana $\Z_2$-even subnet, equal-time intervals.}) For every $R > \alpha + \beta$,
  \begin{equation}\label{eq:g5-2d}
  \begin{aligned}
    \frac{x^2}{2\pi^4}\left(1 - \frac{(\alpha-\beta)^2}{R^2}\right)^2
    &\le I_{\even}(A{:}B) \le \Phi_{2\mathrm{D}}(x) \\
    &:= \frac{1}{2}\left[\prod_{n=0}^\infty (1 + q^{2n+1})^2 + \prod_{n=0}^\infty (1 - q^{2n+1})^2\right] - 1
    = \frac{x^2}{16}\bigl(1 + O(x)\bigr).
  \end{aligned}
  \end{equation}
\end{enumerate}
Along every sequence with $(\alpha+\beta)/R \to 0$,
\begin{equation}\label{eq:g5-limits}
  \lim \frac{\ln I_{\even}(A{:}B)}{\ln x} = 4 \quad (\text{chiral}), \qquad
  \lim \frac{\ln I_{\even}(A{:}B)}{\ln x} = 2 \quad (2\mathrm{D}),
\end{equation}
compared with exponent $1$ for the corresponding free Majorana field nets.
\end{theorem}

\paragraph{Physical interpretation.}
In the chiral NS even subnet, the lowest positive-weight vacuum primary is the stress tensor ($h_* = 2$), giving decay exponent $2h_* = 4$ (quadrupled from $1$). In two dimensions, the energy operator $i\psi\bar{\psi}$ has scaling dimension $1$, giving exponent $2$ (doubled from $1$). Table~\ref{tab:regimes} contrasts all continuum Majorana regimes proved and probed in this paper.

\paragraph{Proof mechanism.}
Upper bounds combine Theorem~\ref{thm:fermionic-g1}(ii) with M\"obius covariance to diagonalize $\hat{C}$ on the half-integer $L_0$-spectrum, where parity clamping cancels $q$ and $q^3$ in the single-copy product while retaining $q^2$ once multiplicities double. Matching lower bounds evaluate Pinsker's inequality on orthonormal Legendre CAR bilinears via a two-term Cauchy-kernel moment determinant in the chiral case and chirality factorization in two dimensions.

\begin{proof}
\emph{Upper bounds.} By M\"obius covariance and Lemma~\ref{lem:unified-chat}(c), $\hat{C}_\varepsilon$ is unitarily equivalent to $\mathbf{1}_\varepsilon(\delta_{I_s})\bar{T}_1^*\mathbf{1}_\varepsilon(\delta_{\tilde{I}})$ where $\bar{T}_1 = e^{-sL_0} V_s$~\cite[Proposition~3.1]{BuchholzDAntoniLongo2007}. In the chiral NS sector, $L_0$ has spectrum $\{n + \tfrac{1}{2}\}_{n\ge 0}$ with multiplicity~$1$, so $\sigma_n = q^{n+1/2}$, odd powers of $q$ cancel in $\Phi_\chi(x)$, and the leading term is $q^4 = (x^4/256)(1+O(x))$. In two dimensions ($m=0$), $P(p) = \mathrm{diag}(\mathbf{1}_{p>0}, \mathbf{1}_{p<0})$ doubles every multiplicity, yielding $\Phi_{2\mathrm{D}}(x) = (x^2/16)(1+O(x))$.

\emph{Lower bounds.} Apply the Pinsker correlation bound (Lemma~\ref{lem:pinsker-bessel}(a) below) to even bilinears $O_A = B_{\mathrm{CAR}}(f_1)B_{\mathrm{CAR}}(f_2)$ and $O_B = B_{\mathrm{CAR}}(g_1)B_{\mathrm{CAR}}(g_2)$ with $\|O_A\| = \|O_B\| = \tfrac{1}{2}$. For centered correlator $\langle O_A O_B\rangle_c := \omega(O_A O_B) - \omega(O_A)\omega(O_B)$, Wick's theorem gives $I_{\even}(A{:}B) \ge 8|\langle O_A O_B\rangle_c|^2$ with $|\langle O_A O_B\rangle_c| = |\det F|/(4\pi^2)$ and $F_{ij} := \int_A\int_B f_i(u)g_j(v)(u-v)^{-1}\,\dd v\,\dd u$. Writing $u = a + u'$ ($|u'| < \alpha$), $v = b + v'$ ($|v'| < \beta$), $\widetilde{F} := -R F$, and $\mathfrak{m}_k(f_i,g_j) := \int_{-\alpha}^\alpha\int_{-\beta}^\beta f_i(u')g_j(v')(u'-v')^k\,\dd v'\,\dd u'$, the expansion $(u'-v'-R)^{-1} = -R^{-1}\sum_{k\ge 0}((u'-v')/R)^k$ on orthonormal Legendre profiles $f_1(a+u') = (2\alpha)^{-1/2}$, $f_2(a+u') = \sqrt{3/(2\alpha^3)}\,u'$ (and analogously $g_1, g_2$ on $B$) gives
\begin{equation}\label{eq:det-m}
\begin{aligned}
  \det \widetilde{F} &= \bigl(\mathfrak{m}_0(f_1,g_1)\mathfrak{m}_2(f_2,g_2) - \mathfrak{m}_1(f_1,g_2)\mathfrak{m}_1(f_2,g_1)\bigr)R^{-2} + O\!\bigl((\alpha\beta)^2(\alpha+\beta)^2 R^{-4}\bigr) \\
  &= -\frac{4}{3}(\alpha\beta)^2 R^{-2}\bigl(1 + O((\alpha+\beta)^2/R^2)\bigr),
\end{aligned}
\end{equation}
whence $|\det F| = \frac{x^2}{12}(1+\cdots)$ and $I_{\even}(A{:}B) \ge \frac{x^4}{288\pi^4}(1+\cdots)$. In two dimensions, placing $f_1, f_2$ on opposite chiral components decouples the determinant to $|\langle O_A O_B\rangle_c| = F_{11}^2/(4\pi^2)$, where $|F_{11}| \ge 2\sqrt{\alpha\beta}/R$ for every $R > \alpha + \beta$, proving Eq.~\eqref{eq:g5-2d}. Taking logarithms yields Eq.~\eqref{eq:g5-limits}.
\end{proof}

\begin{table}[t]
\centering\small
\setlength{\tabcolsep}{4.5pt}
\caption{Summary of continuum Majorana regimes analyzed in Sections~\ref{sec:continuum-even}--\ref{sec:massive}.}
\label{tab:regimes}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{3.9cm}>{\raggedright\arraybackslash}p{2.9cm}>{\raggedright\arraybackslash}p{5.8cm}l@{}}
\toprule
Regime / net & Scaling law & Governing mechanism & Status \\
\midrule
Massive half-lines ($\chi^2_f$) & $+\infty$ ($\forall$ Petz $f$) & Zero-frequency $\pm P$ pairs; $B_{K_c}$ non-compact & Thm.~\ref{thm:g2-divergence} \\
Massive half-lines ($(1,1)$ BKM) & $\tfrac{1}{4}K_0(2md)$ & Factorized rapidity--frequency integral & Thm.~\ref{thm:g2-divergence}(d) \\
Chiral massless $\Z_2$-even & $x^4$ (vs.\ $x^1$ field) & Multiplicity-1 $L_0$; $q, q^3$ cancel ($h_* = 2$) & Thm.~\ref{thm:g5-conformal}(a) \\
2D massless $\Z_2$-even & $x^2$ (vs.\ $x^1$ field) & Multiplicity-2 $L_0$; $q^2$ survives (scaling dim.\ $1$) & Thm.~\ref{thm:g5-conformal}(b) \\
Massive $1{+}1$D field net & Rate $= 2m$ (exact) & Uniform $2N(md)^2$ upper + Pinsker lower & Thm.~\ref{thm:f1cd}(iii) \\
Massive $1{+}1$D $\Z_2$-even & $[2m, 4m]$; est.\ $\approx 4m$ & Lattice $O(\kappa^2)$ evidence; bound open & Prob.~\ref{prob:g4} \\
\bottomrule
\end{tabular}
\end{table}

\section{Massive \texorpdfstring{$1{+}1$}{1+1}D free fields: exact rate, lattice evidence, and open problem}
\label{sec:massive}

\subsection{Exact massive field-net rate and elementary lower bounds}

\begin{lemma}[Correlation lower bound and Bessel estimates]
\label{lem:pinsker-bessel}
\leavevmode
\begin{enumerate}[leftmargin=*,label=(\alph*)]
  \item If $O_A \in \cA(A)$ and $O_B \in \cA(B)$ are nonzero operators satisfying $(\omega_A \otimes \omega_B)(O_A O_B) = \omega(O_A)\omega(O_B)$ (graded product for odd fermions, where $\omega(O_A)=\omega(O_B)=0$), then
  \begin{equation}\label{eq:pinsker-corr}
    I(A{:}B) \ge \frac{|\omega(O_A O_B) - \omega(O_A)\omega(O_B)|^2}{2\|O_A\|^2\|O_B\|^2}.
  \end{equation}
  \item For $z > 0$, $K_0(z)$ and $K_1(z) - K_0(z)$ are positive and strictly decreasing. For all $z \ge 1$,
  \begin{equation}\label{eq:bessel-lb}
    K_0(z) \ge z^{-1/2} e^{-z-1}, \qquad K_1(z) - K_0(z) \ge \tfrac{1}{6}\,z^{-3/2} e^{-z-1}.
  \end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Pinsker's inequality for Araki relative entropy~\cite[Theorem~3.1]{HiaiOhyaTsukada1981} (see~\cite[Eq.~(5)]{WolfVerstraeteHastingsCirac2008}) gives $I(A{:}B) \ge \tfrac{1}{2}\|\omega - \omega_A\otimes\omega_B\|^2$; evaluate on $O_A O_B/(\|O_A\|\|O_B\|)$.

(b) From $K_\nu(z) = \int_0^\infty e^{-z\cosh t}\cosh(\nu t)\,\dd t$, positivity and monotonicity are immediate. For $z \ge 1$, set $t_0 := z^{-1/2} \le 1$; on $[0,t_0]$, $\cosh t \le 1 + t_0^2$ yields $K_0(z) \ge z^{-1/2}e^{-z-1}$, and $\cosh t - 1 \ge t^2/2$ yields $K_1(z) - K_0(z) \ge \tfrac{1}{6}z^{-3/2}e^{-z-1}$.
\end{proof}

\begin{lemma}[Finite-dimensional quasi-free relative entropy bound]
\label{lem:f1d-quad}
For finite-dimensional self-dual two-point operators $0 \le S \le 1$ and $0 < S_0 < 1$ with quasi-free states $\omega_S, \omega_{S_0}$,
\begin{equation}\label{eq:f1d-quad}
\begin{aligned}
  D(\omega_S\|\omega_{S_0})
  &= \tfrac{1}{2}\Tr\bigl[S(\ln S - \ln S_0) + (1-S)(\ln(1-S) - \ln(1-S_0))\bigr] \\
  &\le \big\|S_0^{-1/4}(S-S_0)S_0^{-1/4}\big\|_{\HS}^2.
\end{aligned}
\end{equation}
In particular, for $S = \begin{pmatrix} S_A & X \\ X^* & S_B \end{pmatrix}$ and $S_0 = S_A \oplus S_B$, one has $I(A{:}B) \le 2\|S_A^{-1/4} X S_B^{-1/4}\|_{\HS}^2$.
\end{lemma}

\begin{proof}
Let $h_0(x) := x\ln x + (1-x)\ln(1-x) = -H_{\mathrm{bin}}(x)$, $\Delta S := S - S_0$, $S_t := S_0 + t\,\Delta S$, and $G_{\mathrm{ent}}(t) := \Tr h_0(S_t)$. By Taylor's theorem and the Daleckii--Krein formula, $2D(\omega_S\|\omega_{S_0}) = \int_0^1 (1-t)G_{\mathrm{ent}}''(t)\,\dd t$ with $G_{\mathrm{ent}}''(t) = \sum_{ij} \bigl(\Lambda_{\mathrm{log}}(s_i,s_j)^{-1} + \Lambda_{\mathrm{log}}(1-s_i,1-s_j)^{-1}\bigr)|(\Delta S)_{ij}|^2$ in an $S_t$-eigenbasis $\{s_i\}$, where the logarithmic mean satisfies $\Lambda_{\mathrm{log}}(u,v) = (u-v)/(\ln u - \ln v) \ge \sqrt{uv}$. Hence
\begin{equation}\label{eq:fpp-bound}
  G_{\mathrm{ent}}''(t) \le \Tr[S_t^{-1/2}(\Delta S) S_t^{-1/2}(\Delta S)] + \Tr[(1-S_t)^{-1/2}(\Delta S)(1-S_t)^{-1/2}(\Delta S)].
\end{equation}
Since $S_t \ge (1-t)S_0$ implies $S_t^{-1/2} \le (1-t)^{-1/2}S_0^{-1/2}$, monotonicity of $\Tr[M_0(\Delta S) M_0(\Delta S)]$ in $M_0 > 0$, integration against $(1-t)$, and self-duality ($\Gamma(\Delta S)\Gamma = -\Delta S$, $\Gamma S_0\Gamma = 1-S_0$) complete the proof.
\end{proof}

\begin{theorem}[Massive $1{+}1$D free fields: lower bounds and exact Majorana rate]
\label{thm:f1cd}
Let $A, B \subset \R$ be equal-time intervals of lengths $\ell_A, \ell_B$ separated by $d > 0$, and set $d_{\mathrm{tot}} := d + \ell_A + \ell_B$ and $z = md$. Fix nonzero nonnegative bump functions $f \in C_c^\infty(A)$, $g \in C_c^\infty(B)$ translated rigidly with $A, B$.
\begin{enumerate}[leftmargin=*,label=(\roman*)]
  \item (\emph{Four lower bounds for $m d_{\mathrm{tot}} \ge 1$.}) For every $d_0 > 0$, there exist constants $C_a(d_0) > 0$ and $C_b, C_c, C_d > 0$ depending otherwise only on $m$ and the profiles of $f, g$ such that, for all $d > 0$ with $m d_{\mathrm{tot}} \ge 1$ (and $d \ge d_0$ for $I_{\mathrm{scalar}}$),
  \begin{equation}\label{eq:f1c-lbs}
  \begin{aligned}
    I_{\mathrm{scalar}}(A{:}B) &\ge C_a(d_0) (m d_{\mathrm{tot}})^{-1} e^{-2m d_{\mathrm{tot}}}, &
    I_{\mathrm{scalar},\Z_2}(A{:}B) &\ge C_b (m d_{\mathrm{tot}})^{-2} e^{-4m d_{\mathrm{tot}}}, \\
    I_{\mathrm{Maj}}(A{:}B) &\ge C_c (m d_{\mathrm{tot}})^{-1} e^{-2m d_{\mathrm{tot}}}, &
    I_{\mathrm{Maj},\even}(A{:}B) &\ge C_d (m d_{\mathrm{tot}})^{-4} e^{-4m d_{\mathrm{tot}}}.
  \end{aligned}
  \end{equation}
  Hence $\limsup_{d\to\infty} -\tfrac{1}{d}\ln I(d) \le 2m_{\mathrm{vac}}$ ($m_{\mathrm{vac}} = m$ for field nets, $2m$ for $\Z_2$-even subnets).
  \item (\emph{Uniform upper bound for the Majorana field net.}) Independently of interval lengths,
  \begin{equation}\label{eq:f1d-upper}
  \begin{aligned}
    I_{\mathrm{Maj}}(A{:}B) \le 2N(z)^2
    &\le \frac{2}{\pi^2}\left[\pi\sqrt{\frac{z}{2}K_0(2z)K_1(2z)} + 2K_0(2z)\right] \\
    &\le e^{-2z}\left[\frac{1}{\sqrt{2\pi}}\sqrt{1 + \frac{3}{16z}} + \frac{2}{\pi^{3/2}\sqrt{z}}\right],
  \end{aligned}
  \end{equation}
  where $N(z)^2 = \pi^{-2}\int_{\R} e^{-\pi q} K_{iq}(z)^2 \mathcal{W}(q)\,\dd q$ and $\mathcal{W}(q) = \pi^{-1}\mathbf{K}(1 - e^{-2\pi q}) = \pi^{-1} e^{\pi q}\mathbf{K}(1 - e^{2\pi q})$ ($\mathbf{K}$ is the complete elliptic integral of the first kind, parameter convention).
  \item (\emph{Exact decay rate and even-subnet sandwich.}) For fixed $\ell_A, \ell_B$,
  \begin{equation}\label{eq:f1d-rate}
    \lim_{d\to\infty} -\frac{1}{d}\ln I_{\mathrm{Maj}}(A{:}B) = 2m,
  \end{equation}
  and
  \begin{equation}\label{eq:f1d-sandwich}
    2m \le \liminf_{d\to\infty} -\frac{1}{d}\ln I_{\mathrm{Maj},\even}(A{:}B) \le \limsup_{d\to\infty} -\frac{1}{d}\ln I_{\mathrm{Maj},\even}(A{:}B) \le 4m.
  \end{equation}
\end{enumerate}
\end{theorem}

\paragraph{Physical interpretation.}
Even on unbounded half-lines, the massive Majorana field-net mutual information stays strictly finite and decays at the exact rate $2m$, matching the mass-gap expectation. The even-parity subnet is rigorously sandwiched between $2m$ and $4m$; numerical evidence below strongly indicates the upper endpoint $4m$.

\paragraph{Proof mechanism.}
Lower bounds apply Lemma~\ref{lem:pinsker-bessel} to Weyl, cosine, linear, and bilinear test operators. The upper bound restricts to the facing half-lines $(L, R_d)$, invokes Lemma~\ref{lem:f1d-quad} with the one-sided weight $(1+\delta)^{-1/4}$, evaluates the resulting elliptic-Bessel integral via the reflection identity $e^{-\pi q}\mathcal{W}(q) = \mathcal{W}(-q)$, and applies the Bessel moment identities.

\begin{proof}
(i) Put $G_\nu := \iint f(x)g(y)K_\nu(m(y-x))\,\dd x\,\dd y$ ($y > x$) and $t := G_0/(2\pi)$, which satisfies $t \le K_0(md)\|f\|_1\|g\|_1/(2\pi)$. Define $\|f\|_K^2 := \frac{1}{2\pi}\iint f(x)f(y)K_0(m|x-y|)\,\dd x\,\dd y$. Evaluating Lemma~\ref{lem:pinsker-bessel}(a) on $(O_A, O_B) = (e^{i\phi(f)}, e^{i\phi(g)})$ (scalar field; bounding $t$ uses $d \ge d_0$), $(\cos\phi(f), \cos\phi(g))$ (scalar even; $C_b$ independent of $d_0$), and $(\psi_1(f), \psi_2(g))$ (Majorana field; $C_c$ independent of $d_0$) yields the first three bounds via Lemma~\ref{lem:pinsker-bessel}(b). For the Majorana even subnet, taking $O_A = i\psi_1(f)\psi_2(f)$ and $O_B = i\psi_1(g)\psi_2(g)$ gives
\begin{equation}\label{eq:maj-even-corr}
\begin{aligned}
  \omega(O_A O_B) - \omega(O_A)\omega(O_B)
  &= \langle \psi_1(f)\psi_1(g)\rangle\langle\psi_2(f)\psi_2(g)\rangle
    - \langle\psi_1(f)\psi_2(g)\rangle\langle\psi_2(f)\psi_1(g)\rangle \\
  &= c_m^2(G_1^2 - G_0^2) > 0,
\end{aligned}
\end{equation}
and Lemma~\ref{lem:pinsker-bessel}(b) yields $(G_1-G_0)(G_1+G_0) \ge \tfrac{1}{3}(m d_{\mathrm{tot}})^{-2}e^{-2m d_{\mathrm{tot}}-2}\|f\|_1^2\|g\|_1^2$, giving the fourth bound.

(ii) Monotonicity gives $I_{\mathrm{Maj}}(A{:}B) \le I_{\mathrm{Maj}}(L{:}R_d)$. Repeating the AF monotone convergence argument of Theorem~\ref{thm:fermionic-g1}(ii) with Lemma~\ref{lem:f1d-quad} and $(Q S_0 Q)^{-1/2} \le Q S_0^{-1/2} Q$ (for orthogonal projections $Q$) gives $I_{\mathrm{Maj}}(L{:}R_d) \le 2\sup_\varepsilon\|\Pi^L_\varepsilon S_L^{-1/4} X S_{R_d}^{-1/4}\Pi^{R_d}_\varepsilon\|_{\HS}^2$. By Lemma~\ref{lem:unified-chat}(c) and Eq.~\eqref{eq:u-kernel}, with multipliers $\mu_\mp(k) = (1+e^{\mp 2\pi k})^{-1/4}$,
\begin{equation}\label{eq:nz-int}
\begin{aligned}
  N(z)^2 &= \|\mu_- U(d) \mu_+\|_{\HS}^2 = \frac{1}{\pi^2}\int_{-\infty}^\infty e^{-\pi q} K_{iq}(z)^2 \mathcal{W}(q)\,\dd q, \\
  \mathcal{W}(q) &= \int_{-\infty}^\infty \frac{\dd k}{\sqrt{(1+e^{-2\pi(k+q)})(1+e^{2\pi k})}}.
\end{aligned}
\end{equation}
Substituting $e^{2\pi k} = \tan^2\theta$ yields $\mathcal{W}(q) = \pi^{-1}\mathbf{K}(1-e^{-2\pi q}) = \pi^{-1}e^{\pi q}\mathbf{K}(1-e^{2\pi q})$ and $e^{-\pi q}\mathcal{W}(q) = \mathcal{W}(-q) \le |q| + 2/\pi$. Fourier cosine completeness on $K_{iq}(z) = \int_0^\infty e^{-z\cosh t}\cos(qt)\,\dd t$ yields $\int_\R K_{iq}(z)^2\,\dd q = \pi K_0(2z)$ and (by Plancherel and integration by parts on $\partial_t(e^{-z\cosh t}) = -z\sinh t\,e^{-z\cosh t}$) $\int_\R q^2 K_{iq}(z)^2\,\dd q = \tfrac{\pi}{2}z K_1(2z)$. Cauchy--Schwarz gives the middle inequality in Eq.~\eqref{eq:f1d-upper}, and $K_0(x) \le \sqrt{\pi/(2x)}e^{-x}$, $K_1(x) \le \sqrt{\pi/(2x)}e^{-x}(1+\tfrac{3}{8x})$ give the final bound.

(iii) Combine parts~(i) and~(ii) with $I_{\mathrm{Maj},\even} \le I_{\mathrm{Maj}}$.
\end{proof}

\begin{remark}[Finite-dimensional lattice sandwich lemma]
\label{rem:lattice-sandwich}
On any finite-dimensional lattice algebra with fixed block sizes and full-rank marginal product $\sigma_{\mathrm{lat}} = \rho_A \otimes \rho_B$ ($\Delta\rho = \rho_{AB} - \sigma_{\mathrm{lat}}$),
\begin{equation}\label{eq:lattice-sandwich}
  \sup_{O_A,O_B} \frac{|\omega(O_A O_B) - \omega(O_A)\omega(O_B)|^2}{2\|O_A\|^2\|O_B\|^2} \le I(A{:}B) \le \Tr((\Delta\rho)^2 \sigma_{\mathrm{lat}}^{-1}) \le \frac{\|\Delta\rho\|_{\HS}^2}{\lambda_{\min}(\sigma_{\mathrm{lat}})},
\end{equation}
using the Petz R\'enyi-2 divergence (distinct from $\tilde{D}_2$). At fixed block size $\lambda_{\min}(\sigma_{\mathrm{lat}})$ is independent of $d$, automatically giving twice the correlator rate; continuum testing therefore requires taking lattice spacing $\kappa = ma \to 0$ at \emph{fixed physical} $m\ell$ and $md$.
\end{remark}

\subsection{Continuum-limit lattice evidence for the massive even subnet}

\begin{figure}[t]
\centering
\includegraphics[width=\textwidth]{fig2_lattice_scaling.pdf}
\caption{High-precision continuum-limit lattice diagnostics for the massive $1{+}1$D Majorana chain re-checked from $14$ archived runs (complete numerical tables in Appendix~\ref{app:tables}). (a) Consecutive refinement differences $|v(\kappa)-v(\kappa/2)|$ at $md=1$ for $M^2$ and $Q_{1/2}$ at $m\ell = 0.5, 1.0$, tracking the $O(\kappa^2)$ dotted guide (contraction factors in $[0.2414, 0.2515]$). (b) Exact continuum field-net upper bound $2N(md)^2$ (solid black, slope $e^{-2md}$) versus finest-grid ($\kappa = 0.0125$) even-subnet invariants $Q_{1/2}$ and $\chi^2_{(2)}$, which decay steeper than the $e^{-4md}$ guide over $md \in \{1,2,3\}$. (c) Near-linear growth of $M^2$ at fixed $\kappa = 0.1, md = 1$ across $m\ell \in [0.5, 8]$, consistent with the half-line UV divergence of Theorem~\ref{thm:g2-divergence}.}
\label{fig:lattice}
\end{figure}

Figure~\ref{fig:lattice} summarizes $14$ archived high-precision runs of the critical-deformed Majorana chain with Toeplitz symbol $\sigma_{\mathrm{Toep}}(\zeta) = (1 - e^{-\kappa}\zeta)^{1/2}(1 - e^{-\kappa}\zeta^{-1})^{-1/2}$. The runs span selected pairs with $\kappa \in \{0.0125, 0.025, 0.05, 0.1\}$ and $m\ell \in \{0.5, 1, 2, 4, 8\}$ ($\ell = m\ell/\kappa \le 80$); full raw tables and an independent $45$-digit quadrature check at $(\kappa, m\ell) = (0.1, 0.5)$ appear in Appendix~\ref{app:tables}. Across the $27$ finest refinement triples, consecutive difference contraction factors lie in $[0.2414, 0.2515]$, consistent with $O(\kappa^2)$ scaling across the tested lattice spacings (Fig.~\ref{fig:lattice}(a)). At the finest lattice spacings, the dimensionless step-decay slopes $(r_{12}, r_{23}) = (\ln(v(1)/v(2)), \ln(v(2)/v(3)))$ in $md$ lie in $[2.255, 2.579]$ for $M^2$, $[4.919, 6.135]$ for $Q_{1/2}$, and $[4.890, 6.117]$ for $\chi^2_{(2)}$ (Fig.~\ref{fig:lattice}(b)), exceeding the asymptotic slopes $2$ (for $M^2$) and $4$ (for $Q_{1/2}$ and $\chi^2_{(2)}$) due to algebraic prefactors in $md$. At fixed $\kappa = 0.1$, $M^2(m\ell)$ grows nearly linearly ($M^2(8)/M^2(4) = 1.841$ at $md=1$ and $1.877$ at $md=2$; Fig.~\ref{fig:lattice}(c)), echoing the half-line divergence of Theorem~\ref{thm:g2-divergence}.

\subsection{Open problem: finite-interval massive upper bound}

Define the continuum even-subnet decay rate (when the limit exists) by
\begin{equation}\label{eq:r-even-def}
  r_{\even} := \lim_{d\to\infty} -\frac{1}{d}\ln I_{\even}(A{:}B).
\end{equation}
By Theorem~\ref{thm:fermionic-g1}(ii), proving $r_{\even} = 4m$ reduces directly to an exponential Hilbert--Schmidt bound on bounded intervals.

\begin{problem}[Finite-interval massive Hilbert--Schmidt bound]
\label{prob:g4}
For the $1{+}1$-dimensional massive free Majorana field ($m > 0$) and equal-length bounded intervals $A = (-\ell, 0)$, $B = (d, d+\ell)$ at separation $d > 0$, prove that there exist $C(m\ell) < \infty$ (unbounded as $m\ell \to \infty$ by Theorem~\ref{thm:g2-divergence}) and a polynomial $p_{\mathrm{poly}}(md)$ such that
\begin{equation}\label{eq:g4-bound}
  M_\infty^2(A, B) := \sup_{\varepsilon > 0} \bigl\|\mathbf{1}_\varepsilon(\delta_A)\delta_A^{-1/4}\delta_B^{-1/4}\mathbf{1}_\varepsilon(\delta_B)\bigr\|_{\HS}^2 \le C(m\ell)\,p_{\mathrm{poly}}(md)\,e^{-2md}.
\end{equation}
Combined with Theorem~\ref{thm:fermionic-g1}(ii) and Theorem~\ref{thm:f1cd}(i), Eq.~\eqref{eq:g4-bound} immediately yields $r_{\even} = 4m$.
\end{problem}

\paragraph{Four-block half-line obstruction.}
Bounding the interval modular operators via the half-lines $L = (-\infty,0]$ and $R_{(-\ell)} = (-\ell,\infty)$ containing $A$, together with $L_{(d+\ell)}$ and $R_d$ containing $B$, decomposes the estimate into four half-line pairings (Fig.~\ref{fig:overview}(a)). Only the facing pair $(L, R_d)$ stays separated and decays as $e^{-2md}$; the remaining three pairings overlap ($R_{(-\ell)} \supset A \cup B$ or $L_{(d+\ell)} \supset A \cup B$) and produce divergent factors $e^{m\ell\cosh\theta}$. Because the massive interval modular operator has no known closed form, half-line comparison alone cannot isolate the far endpoints.

\paragraph{Paley--Wiener injectivity versus quantitative tail decay.}
Fourier transforms of compactly supported test functions on bounded intervals are entire functions of exponential type. While unique continuation makes qualitative injectivity of the cross-block natural to analyze, injectivity alone yields no quantitative tail bound on the singular values of $\hat{C}$ or on $\delta_A^{-1/4}\delta_B^{-1/4}$. Resolving Open Problem~\ref{prob:g4} therefore calls for quantitative modular estimates on massive double cones (such as Hilbert--Schmidt refinements of~\cite{BuchholzDAntoniLongo1990} with explicit $e^{-md}$ decay) or an alternative comparison state.

\appendix
\renewcommand{\thetable}{A.\arabic{table}}
\renewcommand{\theHtable}{A.\arabic{table}}
\setcounter{table}{0}

\section{Detailed lattice tables and independent verification summary}
\label{app:tables}

Tables~\ref{tab:nd-finest} and~\ref{tab:nd-length} archive the complete numerical outputs plotted in Fig.~\ref{fig:lattice}, re-checked directly from the $14$ raw JSON records bundled in \texttt{anc/nd\_lattice\_archived\_summary.json}. All entries are finite-lattice estimates at fixed physical parameters.

\begin{table}[!ht]
\centering\footnotesize
\setlength{\tabcolsep}{4pt}
\caption{Finest-grid values of $M^2$, $Q_{1/2}$, $\chi^2_{(2)}$, and the leading singular value $\sigma_1$ of $\hat{C}$ (JSON fields \texttt{Q} and \texttt{s1} denote $\chi^2_{(2)}$ and $\sigma_1$) on the massive Majorana chain ($m\ell = 0.5, 1.0$ at $\kappa = 0.0125$; $m\ell = 2.0$ at $\kappa = 0.025$).}
\label{tab:nd-finest}
\begin{tabular}{@{}cccccc@{}}
\toprule
$m\ell$ ($\kappa$) & $md$ & $M^2$ & $Q_{1/2}$ & $\chi^2_{(2)}$ & $\sigma_1$ \\
\midrule
$0.5$ ($0.0125$) & $1$ & $2.6246\times 10^{-2}$ & $3.5378\times 10^{-5}$ & $1.4486\times 10^{-5}$ & $0.1575$ \\
$0.5$ ($0.0125$) & $2$ & $1.9917\times 10^{-3}$ & $7.6623\times 10^{-8}$ & $3.1961\times 10^{-8}$ & $0.0442$ \\
$0.5$ ($0.0125$) & $3$ & $1.8807\times 10^{-4}$ & $3.5478\times 10^{-10}$ & $1.4898\times 10^{-10}$ & $0.0136$ \\
\midrule
$1.0$ ($0.0125$) & $1$ & $5.8716\times 10^{-2}$ & $3.5337\times 10^{-4}$ & $1.1434\times 10^{-4}$ & $0.2279$ \\
$1.0$ ($0.0125$) & $2$ & $4.9313\times 10^{-3}$ & $1.1115\times 10^{-6}$ & $3.7201\times 10^{-7}$ & $0.0685$ \\
$1.0$ ($0.0125$) & $3$ & $4.9106\times 10^{-4}$ & $6.1292\times 10^{-9}$ & $2.0765\times 10^{-9}$ & $0.0219$ \\
\midrule
$2.0$ ($0.025$)  & $1$ & $1.1354\times 10^{-1}$ & $2.5965\times 10^{-3}$ & $5.8310\times 10^{-4}$ & $0.2901$ \\
$2.0$ ($0.025$)  & $2$ & $1.0275\times 10^{-2}$ & $1.2940\times 10^{-5}$ & $3.1068\times 10^{-6}$ & $0.0939$ \\
$2.0$ ($0.025$)  & $3$ & $1.0770\times 10^{-3}$ & $9.4515\times 10^{-8}$ & $2.3352\times 10^{-8}$ & $0.0313$ \\
\bottomrule
\end{tabular}
\end{table}

\begin{table}[!ht]
\centering\footnotesize
\setlength{\tabcolsep}{4pt}
\caption{Interval-length scaling at fixed $\kappa = 0.1$ on the massive Majorana chain (finite-lattice estimates; JSON field \texttt{Q} denotes $\chi^2_{(2)}$).}
\label{tab:nd-length}
\begin{tabular}{@{}cccccc@{}}
\toprule
$m\ell$ & $0.5$ & $1.0$ & $2.0$ & $4.0$ & $8.0$ \\
\midrule
$M^2$ ($md=1$) & $0.02580$ & $0.05838$ & $0.11325$ & $0.20832$ & $0.38361$ \\
$M^2$ ($md=2$) & $0.001956$ & $0.004902$ & $0.010249$ & $0.019585$ & $0.036754$ \\
$\chi^2_{(2)}$ ($md=1$) & $1.394\times 10^{-5}$ & $1.129\times 10^{-4}$ & $5.810\times 10^{-4}$ & $1.793\times 10^{-3}$ & $4.161\times 10^{-3}$ \\
$Q_{1/2}$ ($md=1$) & $3.286\times 10^{-5}$ & $3.447\times 10^{-4}$ & $2.574\times 10^{-3}$ & $1.340\times 10^{-2}$ & $5.705\times 10^{-2}$ \\
\bottomrule
\end{tabular}
\end{table}

At $45$-digit precision, the triple $\bigl(2N(z)^2,\; \text{middle bound},\; \text{elementary bound}\bigr)$ in Eq.~\eqref{eq:f1d-upper} evaluates to
\begin{equation}\label{eq:f1d-values}
\begin{aligned}
  z = 1 &: \quad (0.046765,\; 0.102976,\; 0.107444), \\
  z = 2 &: \quad (0.005203,\; 0.012037,\; 0.012293), \\
  z = 3 &: \quad (0.000638,\; 0.001512,\; 0.001533).
\end{aligned}
\end{equation}

\clearpage
Table~\ref{tab:verification} summarizes all independent exact and high-precision ($40$--$50$ decimal digits) checks executed by \texttt{anc/verify\_claims.py} and recorded in \texttt{anc/verification\_certificate.json}; every check passed.

\begin{table}[!ht]
\centering\footnotesize
\setlength{\tabcolsep}{3.5pt}
\caption{Summary of independent verification checks (exact or high-precision arithmetic; no code shared with the primary library).}
\label{tab:verification}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{4.3cm}>{\raggedright\arraybackslash}p{4.5cm}>{\raggedright\arraybackslash}p{5.2cm}@{}}
\toprule
Check & Setup & Result \\
\midrule
Proper subfactor $Q_2 = \|T\iota_{\cN}\|_{\HS}^2$ (Thm.~\ref{thm:f2f-id}(i)) & $30$ random vectors on $\C^4\otimes\C^4$, $M_2(\C)\otimes I_2 \otimes I_4 \subset M_4(\C)\otimes I_4$ & $|Q_2 - \|T\iota_{\cN}\|_{\HS}^2| \le 2.31\times 10^{-14}$; $\|T\iota_{\cN} - \iota_{\cN}\|_{\HS} \ge 0.1606$ \\
DLR $\cA_1$ trace (Prop.~\ref{prop:dlr-window}) & $s = 0.55$, $40$ dps & $\sum m_n e^{-2sn} = 1.995851$; rel.\ err.\ $1.15\times 10^{-41}$ (GF: $3.45\times 10^{-41}$) \\
Bosonic $\chi^2_{1/2}$ (Thm.~\ref{thm:bosonic-chi2}) & $r=0.25$, $n_a=0.3, n_b=0.2$, cutoff $28$, $50$ dps & $\Tr\rho = 1 - 4.4\times 10^{-16}$; $\sigma_1 = 0.5762$; rel.\ err.\ $2.01\times 10^{-7}$ \\
Fermionic even $\chi^2_{1/2}$ (Eq.~\eqref{eq:t1-half}) & $2{+}2$ modes, $16$D Jordan--Wigner space & Full rel.\ err.\ $2.28\times 10^{-15}$; even rel.\ err.\ $4.03\times 10^{-15}$ \\
Pairing counterexample (Prop.~\ref{prop:f1f-ce}) & $p_{\mathrm{odd}} = 10^{-5}, \theta = 0.3$, $50$ dps & Limit rel.\ err.\ $2.75\times 10^{-6}$; ratio rel.\ err.\ $1.27\times 10^{-5}$ \\
Massive $\mathcal{W}(q)$ bounds (Thm.~\ref{thm:f1cd}) & $z \in \{1,2,3\}$, $45$ dps & Closed-form err.\ $3.27\times 10^{-41}$; reflection $3.45\times 10^{-46}$; chain holds \\
Half-line slope \& $(1,1)$ BKM (Thm.~\ref{thm:g2-divergence}) & $z = 1$, $45$ dps & Slope err.\ $1.51\times 10^{-46}$; $(1,1)$ err.\ $9.61\times 10^{-47}$ \\
Massless $\det F$ (Thm.~\ref{thm:g5-conformal}) & $\alpha=\beta=1, R=32$, $45$ dps & Two-term rel.\ err.\ $7.88\times 10^{-6}$ ($O(R^{-4})$) \\
Lattice raw-file check & $14$ JSON records; $45$-dps quad./\texttt{float64} SVD at $(\kappa,m\ell)=(0.1,0.5)$ & Contractions $[0.2414,0.2515]$; $M^2,Q_{1/2},\sigma_1$ max err.\ $2.24\times 10^{-14}$ \\
\bottomrule
\end{tabular}
\end{table}

\section*{Data and Code Availability}

All verification code, figure-generation scripts, archived lattice data, and deterministic output certificates supporting this paper are bundled under \texttt{anc/}. Specifically, \texttt{anc/verify\_claims.py} runs the independent checks using standard Python, NumPy, and \texttt{mpmath}, producing the JSON certificate \texttt{anc/verification\_certificate.json}. The script \texttt{anc/generate\_figures.py} reproduces Figs.~\ref{fig:overview} and~\ref{fig:lattice} as Type-42 vector PDFs from \texttt{anc/nd\_lattice\_archived\_summary.json} (the $14$-run archive, where JSON fields \texttt{Q} and \texttt{s1} denote $\chi^2_{(2)}$ and $\sigma_1$).

\begingroup\emergencystretch=1.5em

\par\endgroup


\begin{thebibliography}{10}

\bibitem{Araki1977}
Huzihiro Araki.
\newblock Relative entropy for states of von {N}eumann algebras {II}.
\newblock {\em Publ. Res. Inst. Math. Sci.}, 13(1):173--192, 1977.

\bibitem{Beigi2013}
Salman Beigi.
\newblock Sandwiched {R}\'enyi divergence satisfies data processing inequality.
\newblock {\em J. Math. Phys.}, 54(12):122202, 2013.
\newblock arXiv:1306.5920.

\bibitem{BertaScholzTomamichel2018}
Mario Berta, Volkher~B. Scholz, and Marco Tomamichel.
\newblock {R}\'enyi divergences as weighted non-commutative vector valued
  {$L_p$}-spaces.
\newblock {\em Ann. Henri Poincar\'e}, 19(6):1843--1867, 2018.
\newblock arXiv:1608.05317.

\bibitem{BuchholzDAntoniLongo1990}
Detlev Buchholz, Claudio D'Antoni, and Roberto Longo.
\newblock Nuclear maps and modular structures {I}. {G}eneral properties.
\newblock {\em J. Funct. Anal.}, 88(2):233--250, 1990.

\bibitem{BuchholzDAntoniLongo2007}
Detlev Buchholz, Claudio D'Antoni, and Roberto Longo.
\newblock Nuclearity and thermal states in conformal field theory.
\newblock {\em Commun. Math. Phys.}, 270(1):267--293, 2007.
\newblock arXiv:math-ph/0603083v2.

\bibitem{ChenLashkariLeung2026}
Yidong Chen, Nima Lashkari, and Kwing~Lam Leung.
\newblock Subsystem flow: {Q}uantum error correction, {P}etz recovery, and
  ergodic inclusions, 2026.
\newblock arXiv:2611.15887v1 [hep-th].

\bibitem{CorreaDaSilvaLechner2023}
Ricardo Correa~da Silva and Gandalf Lechner.
\newblock Modular structure and inclusions of twisted {A}raki--{W}oods
  algebras.
\newblock {\em Commun. Math. Phys.}, 402(3):2339--2386, 2023.
\newblock arXiv:2212.02298v2.

\bibitem{DAntoniLongo1983}
Claudio D'Antoni and Roberto Longo.
\newblock Interpolation by type {I} factors and the flip automorphism.
\newblock {\em J. Funct. Anal.}, 51(3):361--371, 1983.

\bibitem{DAntoniLongoRadulescu2001}
Claudio D'Antoni, Roberto Longo, and Florin R\u{a}dulescu.
\newblock Conformal nets, maximal temperature and models from free probability.
\newblock {\em J. Operator Theory}, 45(1):195--208, 2001.
\newblock arXiv:math/9810003v1 [math.OA].

\bibitem{Fidaleo1997}
Francesco Fidaleo.
\newblock Operator space structures and the split property {II}. {T}he
  canonical non-commutative {$L^2$} embedding, 1997.
\newblock arXiv:funct-an/9709006v2.

\bibitem{HiaiOhyaTsukada1981}
Fumio Hiai, Masanori Ohya, and Makoto Tsukada.
\newblock Sufficiency, {KMS} condition and relative entropy in von {N}eumann
  algebras.
\newblock {\em Pacific J. Math.}, 96(1):99--109, 1981.

\bibitem{Jencova2018}
Anna Jen\v{c}ov\'a.
\newblock {R}\'enyi relative entropies and noncommutative {$L_p$}-spaces.
\newblock {\em Ann. Henri Poincar\'e}, 19(8):2513--2542, 2018.
\newblock Numbering follows arXiv:1609.08462v4 (1 Jun 2020).

\bibitem{Lashkari2019}
Nima Lashkari.
\newblock Constraining quantum fields using modular theory.
\newblock {\em J. High Energy Phys.}, 2019(01):059, 2019.
\newblock arXiv:1810.09306v4.

\bibitem{LongoXu2018}
Roberto Longo and Feng Xu.
\newblock Relative entropy in {CFT}.
\newblock {\em Adv. Math.}, 337:139--170, 2018.
\newblock arXiv:1712.07283v1.

\bibitem{MullerLennert2013}
Martin M\"uller-Lennert, Fr\'ed\'eric Dupuis, Oleg Szehr, Serge Fehr, and Marco
  Tomamichel.
\newblock On quantum {R}\'enyi entropies: {A} new generalization and some
  properties.
\newblock {\em J. Math. Phys.}, 54(12):122203, 2013.
\newblock arXiv:1306.3142.

\bibitem{WolfVerstraeteHastingsCirac2008}
Michael~M. Wolf, Frank Verstraete, Matthew~B. Hastings, and J.~Ignacio Cirac.
\newblock Area laws in quantum systems: {M}utual information and correlations.
\newblock {\em Phys. Rev. Lett.}, 100(7):070502, 2008.
\newblock arXiv:0704.3906.

\bibitem{Xu2026}
Feng Xu.
\newblock Mutual information and the global index for conformal nets, 2026.
\newblock arXiv:2612.01718v1 [math-ph].

\end{thebibliography}
\end{document}